\documentclass[11pt,letterpaper]{article}
\newif\ifanonymous
\anonymousfalse
\usepackage{needspace}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{float}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}

\newcommand{\metric}{\mu}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\opt}{opt}

\DeclareMathOperator{\cost}{cost}

\DeclareMathOperator{\supp}{supp}

\newcommand{\dist}{d_{\Gamma}}

\newcommand{\half}{\tfrac12}
\newcommand{\OO}{\widetilde O}
\newcommand{\algTime}{\widetilde O((2+n+m)^{9/2})}
\newcommand{\algPaths}{O((1+m)^2)}
\newcommand{\meet}{\mathbin{\sqcap}}
\newcommand{\joinL}{\mathbin{\sqcup_L}}
\newcommand{\joinR}{\mathbin{\sqcup_R}}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\AddToHook{env/thebibliography/begin}{\small\fontsize{10}{11.5}\selectfont}
\AddToHook{cmd/bibitem/before}{\setlength{\itemsep}{0pt plus .5pt}\setlength{\parskip}{0pt}}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ProofIdea}{\paragraph{Proof idea.}}

\newcommand{\papertitle}{Half-Integral Multiflows for Complete Bipartite Metrics}
\title{\vspace{-20pt}\papertitle}
\hypersetup{pdftitle={\papertitle}}
\ifanonymous
  \author{Anonymous manuscript}
\else
  \author{
  Zongpeng Li\textsuperscript{2,1}\qquad Sirui Liu\textsuperscript{1,2}\\[0.3em]
  {\small \textsuperscript{1}Tsinghua University (Beijing, China)}\\
  {\small \textsuperscript{2}Quan Cheng Laboratory (Shandong, China)}}
\hypersetup{pdfauthor={Zongpeng Li, Sirui Liu}}

\makeatletter
\newcommand{\authorfootnote}{%
  \begingroup
  \renewcommand{\thefootnote}{}%
  \renewcommand{\@makefntext}[1]{\noindent##1}%
  \footnotetext[0]{%
    \begin{tabular}[t]{@{}l@{\quad}l@{}}
      \multicolumn{2}{@{}l@{}}{The authors are listed in alphabetical order by surname.}\\
      Zongpeng Li & Email: \href{mailto:zongpeng@tsinghua.edu.cn}{\nolinkurl{zongpeng@tsinghua.edu.cn}}\\
      Sirui Liu   & Email: \href{mailto:liu-sr24@mails.tsinghua.edu.cn}{\nolinkurl{liu-sr24@mails.tsinghua.edu.cn}}
    \end{tabular}}%
  \endgroup
}
\makeatother

\fi
\date{}
\begin{document}
\maketitle
\vspace{-24pt}
\ifanonymous\else
  \authorfootnote
\fi
\begin{abstract}
In multipath routing, linear programs model network traffic as a multicommodity flow with nonnegative real path rates, whereas real networks forward discrete packets. A basic question is how finely path rates must be split to still achieve the maximum throughput of a continuous flow: for a class of multicommodity flow problems on integer-capacity undirected graphs, what is the smallest denominator $k$ (the \emph{fractionality}) such that every instance admits an optimal flow whose path flows are multiples of $1/k$?

We answer this question for maximum multicommodity flows weighted by complete bipartite metrics: given two nonempty terminal groups of sizes $p$ and $q$, maximize total weighted flow subject to edge capacities, with weight $2$ between distinct terminals in the same group and weight $1$ across groups. For $p,q\ge3$, the fractionality is $2$ when every nonterminal has even total incident capacity, and $4$ for arbitrary integer capacities. Together with known results for $\min(p,q)\le2$, this determines the fractionality for all $p,q\ge1$. Allowing flow only between terminals in the same group and maximizing total throughput gives the same fractionalities for $p,q\ge3$. As a corollary, the case $p=q=3$ settles Karzanov's 1990 half-integrality conjecture for prescribed demands on two disjoint triangles $K_3+K_3$ (Schrijver's Problem~51), determining the fractionality of fixed-demand feasibility for every demand graph. For all $p,q\ge1$, we give a unified deterministic strongly polynomial algorithm that constructs a weighted optimal flow whose path flows are multiples of $1/k$, where $k$ is the corresponding fractionality. In particular, one call to this algorithm decides fractional feasibility for prescribed demands on $K_3+K_3$ and yields a half-integral routing if the demands are feasible and the incident capacities and demands sum to an even number at each vertex. We verify in Lean~4 the fractionality classification for these weighted problems and the correctness and complexity of the algorithm that attains these denominators.
\end{abstract}

\section{Introduction}\label{sec:intro}

In multipath routing, linear programs model network traffic as a multicommodity flow with nonnegative real path rates, whereas real networks forward traffic in discrete packets. Thus, the most direct way to capture this discreteness in the model is to require each path to carry an integer amount of flow. Under this restriction, however, maximizing total throughput is NP-hard in general, and the continuous multicommodity flow model is precisely the linear programming relaxation of this integer problem. This leads to a basic question: how finely must path flows be split to attain the same maximum throughput as in the continuous model? More precisely, for a class of multicommodity flow problems on undirected graphs with integer edge capacities, what is the smallest positive integer $k$ (the \emph{fractionality}) such that every instance admits an optimal flow in which each path carries an integer multiple of $1/k$? If, on the other hand, no such $k$ works for every instance, we say that the class has fractionality $\infty$.

This fractionality depends crucially on which terminals are allowed to communicate. Specifically, we represent the network by an undirected \emph{supply graph} $G$ with integer edge capacities and the communication pattern by a \emph{demand graph} $H$ on the terminals, with one edge for each pair allowed to communicate. In the \emph{maximum multicommodity flow} problem, the goal is to maximize the total flow between the allowed terminal pairs subject to the edge capacities, without prescribing how much flow any particular pair must carry. When $H$ consists of a single edge $K_2$, the maximum flow theorem and integral augmentation algorithm of Ford and Fulkerson~\cite{FF56,FF57} give \mbox{fractionality $1$}. When $H$ consists of two disjoint edges $K_2+K_2$, Hu~\cite{Hu63} showed that the fractionality is $2$ in general, and Rothschild and Whinston~\cite{RW66b} further showed that it drops to $1$ if the sum of the incident edge capacities is even at every nonterminal, a condition known as the \emph{inner Euler condition}. If we add a third disjoint pair, so that $H=K_2+K_2+K_2$, the fractionality rises to $\infty$~\cite{Kar89,Hir14}. Yet if we lift the pairing restriction and allow any two distinct terminals to communicate, the picture changes: Lov\'asz and Cherkassky~\cite{Lov76,Che77} independently showed that for the complete graph $H=K_n$, however large $n\ge 3$ may be, the fractionality is only $2$ in general and $1$ under the inner Euler condition.

Partitioning the terminals into two nonempty groups of sizes $p$ and $q$ gives rise to two closely related maximization problems. The first allows communication only between distinct terminals in the same group. Its demand graph is therefore the disjoint union of two complete graphs, $K_p+K_q$, and the objective is to maximize the total flow between terminals in the same group. The second also allows communication across groups and maximizes the total flow weighted by the complete bipartite metric $d_{K_{p,q}}$, which assigns weight $2$ to pairs of distinct terminals in the same group and weight $1$ to pairs in different groups. Hirai's transfer theorem~\cite[Theorem~7.5(1)]{Hir14} connects the two problems: for any positive even integer $k$, if the weighted problem always admits a $1/k$-integral optimum under the inner Euler condition, then the unweighted problem also always admits a $1/k$-integral optimum under the same condition. For the weighted problem, when $\min(p,q)\le 2$, the integrality theorem of Karzanov and Manoussakis for $K_{2,r}$~\cite{KM96} implies that an integral optimum always exists under the inner Euler condition and that a half-integral optimum always exists for general integer capacities. When $\min(p,q)\ge 3$, however, the fractionality of both problems remained open.

In contrast to the maximization problems above, the \emph{multicommodity flow feasibility problem} prescribes a demand on each edge of the demand graph $H$ and asks whether all demands can be met simultaneously subject to the edge capacities. For integer capacities and demands, Lomonosov~\cite{Lom85} showed that the fractionality is $\infty$ when $H$ consists of three pairwise disjoint edges. Since the demands on all other edges can be set to zero, the same conclusion holds for any demand graph containing three pairwise disjoint edges. Among the remaining demand graphs, the only one whose fractionality was still undetermined was the union of two disjoint triangles, $K_3+K_3$~\cite{Hir12}.

At the 1990 International Congress of Mathematicians in Kyoto, Karzanov~\cite{Kar91} conjectured that, for $K_3+K_3$, integer capacities and demands satisfying the joint Euler condition (the incident capacities and demands sum to an even number at every vertex) admit a half-integral feasible flow whenever they admit a fractional one. Schrijver included this conjecture as Problem~51 in the list of 75 open problems at the end of \emph{Combinatorial Optimization: Polyhedra and Efficiency}~\cite[pp.~1453--1461]{Sch03}.\footnote{Problem~3 is the Hirsch conjecture that a $d$-dimensional polytope with $f$ facets has graph diameter at most $f-d$. Santos~\cite{San12} gave a counterexample, and a recent preprint by OpenAI~\cite{OAI26} gives a counterexample to its polynomial version. Problem~4 asks whether a maximum flow in a network with $n$ vertices and $m$ arcs can be found in $O(nm)$ time. Orlin~\cite{Orl13} answered this question affirmatively.} Problem~52 asks whether, for each demand graph with no three pairwise disjoint edges, there is a common denominator $k$ such that every feasible instance admits a $1/k$-integral flow. Hirai~\cite{Hir12} answered Problem~52 affirmatively and reduced $K_3+K_3$ feasibility to the weighted maximum multiflow problem for $p=q=3$. To settle Problem~51, it therefore suffices to show that this weighted problem always has a half-integral optimum under the inner Euler condition.

For all $p,q\ge 3$, Hirai~\cite[Theorem~1.4]{Hir12} proved that the $d_{K_{p,q}}$-weighted maximum multiflow problem has a $1/12$-integral optimum under the inner Euler condition. Doubling the capacities and halving the resulting flow gives a $1/24$-integral optimum for arbitrary integer capacities. The transfer theorem and the reduction above give the same upper bounds for unweighted maximum multiflow on two cliques and for feasibility on two triangles, respectively. For the latter problem, a lower bound of $4$ for arbitrary integer capacities was already known~\cite[Section~1]{Hir12}. The obstacle behind the bound of $12$ is that \emph{splitting off one unit of capacity} can fail when $p,q\ge 3$. From Lov\'asz~\cite{Lov76} to Karzanov and Manoussakis~\cite{KM96}, the basic operation is the same: choose two edges $uv$ and $vw$ incident to a nonterminal $v$, reduce their capacities by one each, and add an edge $uw$ of capacity one so that some flow can bypass $v$. As long as each step preserves the optimum, we can induct on the total edge capacity and recover an integral optimum in the original graph by routing the flow on the new edge along $u$-$v$-$w$. When $p,q\ge 3$, however, a nonterminal may have the following property: whichever pair of incident edges we choose, splitting off one unit strictly decreases the optimum. To preserve the optimum, Hirai therefore turned to fractional splitting-off. Repeated splits can require successively finer units of capacity, pushing the upper bound on fractionality obtained by the proof up to $12$.

We determine the fractionality of all three problems. For both maximum multicommodity flow problems with $p,q\ge 3$ and integer-demand feasibility on $K_3+K_3$, it is $2$ under the respective Eulerian conditions and $4$ for arbitrary integer capacities, settling Schrijver's Problem~51. Our proof starts with vertex splitting. In the reduced unit-capacity graph, each nonterminal (an inner vertex) has four incident edges. Pairing these edges and replacing each pair by a single edge removes the vertex. If any of the three pairings preserves the optimum, induction gives a half-integral optimum on the smaller graph, which lifts to the original graph. Thus, in a minimal counterexample, all three splits at every inner vertex must strictly decrease the optimum. We use this condition to determine how an optimal flow can pass through the graph.

First suppose that some internal edge (an edge joining two inner vertices) is saturated in every optimal flow. If an optimum uses this edge only for flow between terminals of one group, we can cut along it and apply induction. If no such edge admits this cut, we prove that every optimum sends exactly half a unit of flow for each group across every such edge. Thus, when we cut along these edges, we already know how much flow of each group must be rejoined at each cut. This lets us reduce each piece to the known case $\min(p,q)\le 2$ and rejoin the paths to obtain a half-integral optimum in the original graph.

Now suppose there is no such internal edge. After treating the case that reduces to $K_{2,2}$ and decomposing along bridges, it remains to consider the case in which the subgraph induced by the inner vertices is bridgeless. We return to vertex splitting and ask how much each of the three splits lowers the optimum. For any terminal metric with maximum reward $D$ per unit of flow, we prove that the three losses at an inner vertex with four unit-capacity edges sum to at most $2D$. Using the parity of the losses and comparing splits at adjacent vertices, we show that each inner vertex has two edges to distinct terminals in the same group. Joining these two edges at each inner vertex gives an integral optimum. Pairing them in a split at any one of these vertices therefore preserves the optimum, contradicting the strict loss of every split in a minimal counterexample.

On the algorithmic side, for fixed $p,q\ge3$, Hirai~\cite{Hir12,Hir14} already gave a strongly polynomial algorithm for inner Eulerian instances, but his algorithm guarantees only a $1/12$-integral optimum. Our proof gives a way to construct a half-integral optimum, but if we follow the proof and expand each edge into unit-capacity edges, that step alone can take exponential time. To avoid this expansion, we first find an optimal fractional flow by linear programming and use it to decompose the original problem into subproblems. The edge capacities we need to handle in each subproblem are bounded in terms of the number of edges in the original graph. We solve each subproblem once, multiplying its flow by the number of times it occurs in the decomposition when we combine the solutions. Here $n$ and $m$ count vertices and edges, and $\widetilde O$ suppresses polylogarithmic factors. For arbitrary $p,q\ge1$, we can construct an optimal flow with the corresponding fractionality guarantee in $\algTime$ arithmetic operations and comparisons, and represent it by $\algPaths$ simple paths with their flow amounts.

\paragraph{Formal verification.}
Our \href{https://github.com/rtyu-1/bipartite-metric-multiflows}{Lean~4 formalization} proves the exact fractionality of the weighted maximum multicommodity flow problem for all $p,q\ge1$ and derives the exact fractionality for prescribed demands on $K_3+K_3$. For these weighted problems it also verifies the construction and denominators of optimal path flows, the dual edge lengths certifying optimality, and the bounds on path count, arithmetic operations and bit length. For unweighted maximum multicommodity flow on $K_p+K_q$, Lean proves the denominator lower bounds and bounds the denominator of the optimal total flow. The upper bound on individual path-flow denominators follows from Hirai's transfer theorem~\cite[Theorem~7.5(1)]{Hir14}.

\paragraph{Organization of the paper.}
Section~\ref{sec:related} reviews related work, Section~\ref{sec:main-results} states the main results, Section~\ref{sec:overview} outlines the proof, and Section~\ref{sec:prelim} introduces the network model, its dual, and the reductions used in the induction. Sections~\ref{sec:free} and~\ref{sec:norm} prove half-integrality according to whether an internal edge can have positive length. Section~\ref{sec:classification} establishes the exact fractionality and derives the result for prescribed demands on two triangles. Section~\ref{sec:preprocess} gives the strongly polynomial algorithm for arbitrary terminal group sizes and uses it to decide feasibility for prescribed demands on $K_3+K_3$. Appendix~\ref{app:fast} proves the arithmetic complexity bound.

\section{Related Work}\label{sec:related}

\subsection{Fractionality of multicommodity flows}

The feasibility problem asks whether all prescribed demands on $H$ can be met within the edge capacities. Both demands and capacities are integers. For $H=K_2+K_2$, Hu~\cite{Hu63} proved that the fractionality is $2$. Rothschild and Whinston~\cite{RW66a} proved that it is $1$ under the Euler condition, which requires the sum of the capacities and demands incident to each vertex to be even. Seymour~\cite{Sey80} treated $K_4$, Lomonosov's theorem~\cite{Lom85} also covers $C_5$, and Karzanov~\cite{Kar87} determined the fractionality for $K_5$. Lomonosov~\cite{Lom85} also proved that the fractionality is infinite whenever $H$ contains three pairwise disjoint edges. Among demand graphs of matching number at most $2$, only the exact fractionality of $K_3+K_3$ remained open. Karzanov~\cite{Kar91} conjectured that every fractionally feasible $K_3+K_3$ instance satisfying the Euler condition admits a half-integral routing (Schrijver's Problem~51~\cite{Sch03}). On the dual side, Hirai~\cite[Theorem~1.3]{Hir10} proved an integral metric packing theorem for $K_3+K_3$. When integer edge lengths sum to an even number on each cycle, a nonnegative integer combination of metrics from four families is bounded by the length of each supply edge and equals the shortest-path distance for each demand pair. For feasible flows, Hirai~\cite[Theorem~1.3]{Hir12} obtained the upper bound $12$ under the Euler condition. Doubling both capacities and demands gives the general upper bound $24$. Corollary~\ref{cor:karzanov} gives the exact values $2$ and $4$, completing the fractionality classification for every fixed demand graph.

In a maximum multicommodity flow, the pairwise flow amounts are chosen to maximize their weighted sum under the edge capacities, with nonnegative integer weights. For two specified terminal pairs, Ding et al.~\cite{DTYZ26} gave a polynomial-time algorithm for maximum integral biflow on Seymour graphs. In these graphs, for every integer capacity assignment, the maximum integral biflow value equals the minimum total capacity of edges whose removal disconnects both terminal pairs. When all distinct terminal pairs have weight $1$, Lov\'asz and Cherkassky~\cite{Lov76,Che77} proved that arbitrary integer capacities admit a half-integral optimum, and that an integral optimum exists under the inner Euler condition, which requires the total capacity incident to each nonterminal to be even. For the integral problem with all terminal pairs allowed, Iwata and Yokoi~\cite{IY23} gave a strongly polynomial algorithm for maximizing total flow. The half-integrality and inner Eulerian integrality results also hold for the complete bipartite metric $d_{K_{p,q}}$ when $\min(p,q)\le 2$, by the theorem of Karzanov and Manoussakis for $K_{2,r}$~\cite{KM96}. Which terminal weights, more generally, guarantee finite fractionality? In the unweighted case the demand graph simply specifies which terminal pairs may communicate. Through the dual problem, Karzanov~\cite{Kar89} found a necessary condition for finite fractionality, called property P: for any three pairwise intersecting maximal independent sets of the demand graph, the three pairwise intersections coincide. He conjectured that every demand graph with this property has fractionality $1$, $2$, or $4$~\cite{Kar91}. Building on Karzanov's work on metric weights~\cite{Kar98a,Kar98b}, Hirai extended the dual analysis to general terminal weights~\cite{Hir09,Hir11}. He went on to characterize the weights of finite fractionality and conjectured that the finite values are again $1$, $2$, and $4$~\cite{Hir14}. For the complete bipartite metrics $d_{K_{p,q}}$ considered here, Hirai proved that when $\min(p,q)\ge 3$, there is always a $1/12$-integral optimum under the inner Euler condition, and hence a $1/24$-integral optimum for arbitrary integer capacities~\cite[Theorem~1.4]{Hir12}. We determine the two fractionalities as $2$ and $4$, completing the classification for all $p,q\ge 1$. Together with the known lower bounds~\cite{Kar89}, Hirai's transfer theorem~\cite[Theorem~7.5(1)]{Hir14} gives the same exact values for unweighted maximum multicommodity flow with demand graph $K_p+K_q$ when $p,q\ge 3$.

Vanetik~\cite[Theorem~4.2 and Corollary~4.3]{Van12} also studied fractionality for the disjoint union of two cliques $K_p+K_q$. For $p,q\ge 3$, the upper bounds in that paper are $2$ under the inner Euler condition and $4$ for arbitrary integer capacities, in agreement with Theorem~\ref{thm:classification} and Corollary~\ref{cor:same-color}. However, Claim~3.2 used in that proof already fails for two disjoint triangles, and the same counterexample extends to $K_p+K_q$ for every $p,q\ge 3$ (Appendix~\ref{app:packing-augmentation}).

Hirai~\cite[Section~3]{Hir12} compared the three ways to split a vertex of degree four. When every unit split would decrease the optimum, he used fractional splits to continue the reduction and proved that every inner Eulerian instance has a $1/12$-integral optimum. Here a potential labels the network vertices by vertices of an auxiliary graph and fixes the terminals. It is optimal if it minimizes the sum, over all edges, of the capacity times the distance between the endpoint labels. Hirai also obtained a half-integral optimum for inner Eulerian instances in which, for each inner vertex, some optimal potential labels it away from the center $O$~\cite[Lemma~2.4 and Corollary~3.9]{Hir12}. We also start with these three splits. We find that even when unit splitting cannot continue, the flow allocation on some edges is already determined. On each such edge of capacity $1$, every optimal flow sends exactly half a unit between terminals in the first group and half a unit between terminals in the second. Knowing how much flow each group must send lets us cut the network along these edges and solve the pieces separately. To reassemble the local solutions, we partition the network by distance to terminals and use these regions to determine which path fragments can be joined. Similar ways of joining paths occur in work on minimum-cost multiflows in undirected networks~\cite{Kar94,BK12}.

\subsection{Strongly polynomial construction}

Karzanov and Manoussakis~\cite{KM96} gave a strongly polynomial algorithm that constructs an integral optimum for $d_{K_{2,r}}$ under the inner Euler condition. When both parts have at least three terminals ($p,q\ge 3$), Hirai~\cite[Theorem~5.4]{Hir14} gave a strongly polynomial algorithm for fixed $p,q$ that constructs a $1/12$-integral optimum in the inner Eulerian case. Doubling capacities gives a $1/24$-integral optimum for arbitrary integer capacities. Tardos~\cite{Tar86} and Vavasis and Ye~\cite{VY96} give strongly polynomial methods for these small-coefficient linear programs. We use the proximity bound of Dadush, Natura and V\'egh~\cite{DNV20} to recover a flow on arcs whose dual constraints hold with equality (Lemma~\ref{lem:raw-stock}).

Hirai~\cite[Section~5.4.2]{Hir14} reduces large capacities by value-preserving splits. Section~\ref{sec:preprocess} decomposes the capacity vector of the original graph using an optimal flow. For all $p,q\ge1$, the algorithm constructs an optimum of the stated fractionality on $\algPaths$ paths and a dual certificate in $\algTime$ operations and comparisons, where $n,m$ count the original vertices and edges.

\section{Main Results}\label{sec:main-results}
We state the main results here. Section~\ref{sec:prelim} gives the full definitions and notation.

\begin{theorem}[Fractionality of maximum multicommodity flows weighted by complete bipartite metrics]\label{thm:classification}
For all integers $p,q\ge3$, the maximum multicommodity flow problem weighted by the complete bipartite metric $d_{K_{p,q}}$ has fractionality $2$ under the inner Euler condition and $4$ for arbitrary integer capacities.
\end{theorem}

Table~\ref{tab:history} summarizes the results for all complete bipartite metrics with $p,q\ge1$ and the two corollaries below for prescribed demands on $K_3+K_3$ and unweighted maximum multicommodity flow on $K_p+K_q$.

\begin{table}[!htbp]
\centering\small
\renewcommand{\arraystretch}{1.15}
\setlength{\abovecaptionskip}{3pt}
\setlength{\belowcaptionskip}{7pt}
\setlength{\belowrulesep}{4pt}
\caption{Fractionality by problem. The values are symmetric in $p,q$. The fixed-demand row assumes nonnegative integer demands and uses the joint Euler condition on capacities and demands. All other rows use the inner Euler condition.}\label{tab:history}
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}Xcc>{\raggedright\arraybackslash}p{.27\textwidth}@{}}
\toprule
Problem & \shortstack{Fractionality\\under the\\Euler condition} & \shortstack{Fractionality for\\arbitrary integer\\capacities} & Source of upper bound\\
\midrule
Maximum flow weighted by $d_{K_{1,1}}$ or $d_{K_{1,2}}$ & $1$ & $1$ & Maximum-flow integrality and path metrics~\cite[Corollary~4.8]{Hir13}\\
Other $d_{K_{p,q}}$ with $\min(p,q)\le2$ & $1$ & $2$ & \cite{KM96}\\
$d_{K_{p,q}}$ with $\min(p,q)\ge3$ & $2$ & $4$ & Theorem~\ref{thm:classification}\\
\midrule
Fixed-demand feasibility on $K_3+K_3$ & $2$ & $4$ & Corollary~\ref{cor:karzanov}\\
Unweighted maximum multiflow on $K_p+K_q$ ($p,q\ge3$) & $2$ & $4$ & Theorem~\ref{thm:classification} and Hirai~\cite{Hir14}\\
\bottomrule
\end{tabularx}
\end{table}

Since fixed-demand feasibility on two triangles reduces to maximum multicommodity flow weighted by $d_{K_{3,3}}$, the half-integrality conclusion of Theorem~\ref{thm:classification} for $p=q=3$ settles Schrijver's Problem~51.

\Needspace{4\baselineskip}
\begin{corollary}[Karzanov's half-integrality conjecture, Schrijver's Problem~51]\label{thm:main}\label{cor:karzanov}\label{cor:quarter}
For the multicommodity flow feasibility problem with demand graph $K_3+K_3$, the fractionality is $2$ under the joint Euler condition and $4$ for arbitrary integer capacities and demands.
\end{corollary}

This determines the fractionality of the multicommodity flow feasibility problem for every fixed demand graph.

The upper bounds below follow from Theorem~\ref{thm:classification} and Hirai's transfer theorem~\cite[Theorem~7.5(1)]{Hir14}.

\begin{corollary}[Fractionality of unweighted maximum multicommodity flow on two disjoint cliques]\label{cor:same-color}
For all integers $p,q\ge3$, the unweighted maximum multicommodity flow problem with demand graph $K_p+K_q$ has fractionality $2$ under the inner Euler condition and $4$ for arbitrary integer capacities.
\end{corollary}

For complete bipartite metrics, we give a uniform strongly polynomial algorithm that attains the stated fractionality.

\begin{theorem}[Strongly polynomial construction]\label{thm:general-algorithm}
Let $G=(V,E)$ be an undirected supply graph with nonnegative integer edge capacities and two nonempty terminal groups of sizes $p,q$. Write $n=|V|$, $m=|E|$, and $N=2+n+m$. A deterministic algorithm uses $\OO(N^{9/2})$ arithmetic operations and comparisons to construct a $d_{K_{p,q}}$-weighted optimal multicommodity flow represented by $\algPaths$ simple paths in the original graph with their flow amounts, and to return nonnegative dual edge lengths certifying its optimality.

For $p,q\ge3$, the algorithm constructs a half-integral optimum when the input is promised to be inner Eulerian and a quarter-integral optimum for arbitrary integer capacities. For $\min(p,q)\le2$, the respective guarantees are integral and half-integral. For $K_{1,1}$ and $K_{1,2}$, up to exchanging the groups, the algorithm constructs an integral optimum for arbitrary integer capacities. All intermediate rational numbers have encoding length polynomial in the input size.
\end{theorem}

For prescribed demands on $K_3+K_3$ (Corollary~\ref{cor:karzanov}), a single call to the algorithm of Theorem~\ref{thm:general-algorithm} decides fractional feasibility. If the instance is feasible, a new path decomposition represents the routing by at most $12m$ simple paths in the original graph, each with its flow amount. The routing is half-integral under the joint Euler condition and quarter-integral for arbitrary integer capacities and demands. The decision and construction together take $O(n)+\OO((m+1)^{9/2})$ arithmetic operations and comparisons.

\section{Proof overview}\label{sec:overview}

We begin with the upper bounds in Theorem~\ref{thm:classification}. For arbitrary integer capacities, doubling every edge capacity makes the instance inner Eulerian. Halving a half-integral optimum for the doubled instance then gives a quarter-integral optimum for the original one. In the inner Eulerian case, we replace each edge by parallel unit edges and each nonterminal of degree greater than $4$ by vertices of degree $4$~\cite[Section~2.1]{Hir12}. After the reductions in Section~\ref{sec:instance-reduction}, every edge has capacity $1$ and every nonterminal has degree $4$. We call an edge \emph{internal} if both endpoints are nonterminals and a \emph{terminal edge} if it is incident to a terminal. A path that passes through a terminal can be split there without decreasing its reward. We can therefore solve the connected components of the subgraph induced by the nonterminals independently. It suffices to find a half-integral optimum when that subgraph is connected. We give the existence proof in four steps, arguing by induction on graph size through a minimal counterexample, and then explain how the proof leads to the strongly polynomial algorithm of Theorem~\ref{thm:general-algorithm}.

The proof repeatedly uses the linear programming dual of the multicommodity flow problem. It is difficult to see directly how an optimal flow distributes traffic over individual edges, but complementary slackness~\cite[Lemma~2.2]{Hir12} gives two constraints. Every optimal flow saturates every edge of positive dual length, and every path carrying positive flow must be a shortest path for the dual lengths. Together these constraints restrict which terminals a path through a given edge can connect. By Karzanov's metric duality theorem~\cite{Kar98a,Kar98b}, with the terminal metric doubled we may choose optimal dual lengths given by a vertex labeling in the auxiliary bipartite graph $\Gamma_{p,q}$ of Figure~\ref{fig:metric-tree}, as stated in~\cite[Theorem~2.1]{Hir12}. Color the two terminal groups red and blue. The vertices of $\Gamma_{p,q}$ are the red and blue terminals, a midpoint $M_{ab}$ for each red--blue pair, and a common center $O$. All its edges have length $1$. Each terminal is labeled by itself, and the dual length of each edge of the supply graph is the distance between its endpoint labels in $\Gamma_{p,q}$. Terminals of opposite colors are at distance $2$, and distinct terminals of the same color are at distance $4$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.9cm,y=.9cm,every node/.style={font=\small},
 rootA/.style={circle,draw=red!65!black,fill=red!7,inner sep=2pt},
 rootB/.style={circle,draw=blue!65!black,fill=blue!7,inner sep=2pt},
 pt/.style={circle,fill=black,inner sep=1.5pt}]
\node[rootA] (a1) at (0,2) {$a_1$};
\node[rootA] (a2) at (0,-1) {$a_2$};
\node[rootB] (b1) at (4,2) {$b_1$};
\node[rootB] (b2) at (4,-1) {$b_2$};
\node[pt,label=above:$M_{11}$] (m11) at (2,2) {};
\node[pt,label=left:$M_{12}$] (m12) at (1,.5) {};
\node[pt,label=right:$M_{21}$] (m21) at (3,.5) {};
\node[pt,label=below:$M_{22}$] (m22) at (2,-1) {};
\node[circle,draw,fill=white,inner sep=2pt] (O) at (2,.5) {$O$};
\begin{pgfonlayer}{background}
\foreach \i in {1,2}{\foreach \j in {1,2}{
\draw[gray] (a\i)--(m\i\j)--(b\j);
\draw[dashed] (O)--(m\i\j);}}
\end{pgfonlayer}
\node at (2,-2.23) {$d_\Gamma(a_i,b_j)=2,\quad d_\Gamma(a_1,a_2)=4$};
\end{tikzpicture}
\caption{A subgraph of $\Gamma_{p,q}$ with two terminals from each group, the four corresponding midpoints, and the center $O$. All solid and dashed edges have length $1$.}\label{fig:metric-tree}
\end{figure}

\paragraph{Step 1. Rule out splittable vertices so that only the center and midpoint labels remain at nonterminals.}
To induct on graph size, the most direct move is to pair the four edges incident to a nonterminal of degree $4$, replace each pair by a shortcut, and delete the vertex. Figure~\ref{fig:three-splits} shows the three possible splits. If one preserves the real optimum, induction gives a half-integral optimum on the smaller graph. Expanding the two shortcuts and removing any resulting cycles gives a half-integral optimum on the original graph. Thus in a minimal counterexample all three splits at every nonterminal strictly decrease the optimum. Lemma~\ref{lem:unsplittable-labels}, which follows from Hirai~\cite[Proposition~3.6]{Hir12}, then excludes terminal labels at nonterminals. Its only possible labels are the center $O$ and the midpoints $M_{ab}$.

\begin{figure}[!htbp]
\centering
\newcommand{\splitOriginalVertex}{Original vertex}
\begin{tikzpicture}[x=1cm,y=1.09cm,dot/.style={circle,fill,inner sep=1.4pt},every node/.style={font=\small}]
\foreach \x/\y/\id in {0/0/orig,4.2/0/one,8.4/0/two,12.6/0/three}{
 \begin{scope}[shift={(\x,\y)}]
 \node[dot,label=left:$1$] (a\id) at (-1.15,.65) {};
 \node[dot,label=right:$2$] (b\id) at (1.15,.65) {};
 \node[dot,label=left:$3$] (c\id) at (-1.15,-.65) {};
 \node[dot,label=right:$4$] (d\id) at (1.15,-.65) {};
 \end{scope}
}
\node[dot,label={[xshift=2pt]right:$v$}] (v) at (0,0) {};
\foreach \j in {a,b,c,d}{\draw[thick] (v)--(\j orig);}
\draw[thick] (aone)--(bone) (cone)--(done);
\draw[thick] (atwo)--(ctwo) (btwo)--(dtwo);
\draw[thick] (athree)--(dthree);
\draw[thick,preaction={draw=white,line width=3pt}] (bthree)--(cthree);
\foreach \x/\y/\lab in {0/0/{\splitOriginalVertex},4.2/0/{$12\mid34$},8.4/0/{$13\mid24$},12.6/0/{$14\mid23$}}{
\node at (\x,\y-1.13) {\lab};}
\end{tikzpicture}
\caption{The three splits of a degree-four inner vertex. The numbers identify the incident edge ends. Each pair is joined by a shortcut. The crossing in the last panel is not a vertex.}\label{fig:three-splits}
\end{figure}

\Needspace{5\baselineskip}
\paragraph{Step 2. Show that red and blue flow each take half of every internal edge of positive dual length.}
Consider an internal edge of positive length under some optimal potential. Since nonterminals can carry only center or midpoint labels, a shortest path of length $2$ between opposite colors cannot traverse this edge. By complementary slackness every optimal flow saturates the edge, and every path through it joins two red or two blue terminals. If the edge could carry entirely red or entirely blue flow without loss of optimality, we could cut it, find a half-integral optimum on the smaller graph by induction, and rejoin the paths in the original graph. This contradicts minimality. Thus both the all-red and the all-blue cuts fall short of the target value for the cut graph. Yet if we cut any optimum of the original graph and divide the capacity according to the red and blue flow that actually traverses the edge, we attain that target. In doubled metric units, bipartiteness of $\Gamma_{p,q}$ and inner Euler parity imply that each pure-color choice falls short by at least~$2$. On the other hand, shifting $x$ units of capacity from one color to the other changes the optimum of the cut graph by at most $4x$. Starting from all blue, making up the gap of at least $2$ therefore requires at least half a unit of red flow. Starting from all red likewise requires at least half a unit of blue flow. Since the edge has capacity $1$, every optimum sends exactly half a unit of each color through it. Section~\ref{sec:free} gives the cut construction and proves these estimates.

\paragraph{Step 3. Cut the internal edges of positive length and reduce each component to $K_{2,r}$.}
Every internal edge of positive dual length carries half a unit of red and half a unit of blue. When we cut all these edges at once, the amount of each color to be sent between components is therefore fixed. Section~\ref{sec:free} shows that after doubling capacities in each component to recover an inner Eulerian instance with integer capacities, each component reduces to a $K_{2,r}$ problem, which has an integral optimum by~\cite{KM96}. To piece the integral solutions together in the original graph, we choose for each cut edge an optimal potential that gives it positive length. Then, for each edge of the graph, we add up the lengths it receives under these labelings. In this way every cut edge has positive length. Section~\ref{sec:free} shows how to use these lengths to decide which path segments of the same color to join so that each resulting path connects two distinct terminals. Rejoining the segments in the original graph and halving the flow gives a half-integral optimum.

\paragraph{Step 4. Handle the case in which all internal edges have zero dual length.}
In the remaining case every optimal potential gives length zero to every internal edge, so all nonterminals have the same label by connectedness. If a constant midpoint $M_{ab}$ attains the optimum, we merge the red terminals other than $a$ into one terminal, and the blue terminals other than $b$ into another. This reduces the problem directly to $K_{2,2}$ and gives an integral optimum by~\cite{KM96}. Otherwise, assigning the center $O$ to every nonterminal is the unique optimal potential. Every terminal edge must then be saturated and every path carrying flow connects terminals of the same color. If the internal subgraph has a bridge, Section~\ref{sec:bridge-case} uses uniqueness of this optimal potential to show that we can separate the graph there, solve the two sides recursively, and rejoin the results. If the internal subgraph is bridgeless, some optimal flow has spare capacity on every internal edge at once. Each of the three splits incurs a positive loss, but their sum is bounded. By parity, only two triples of losses are possible, up to order. Section~\ref{sec:finish} compares adjacent nonterminals via Lemmas~\ref{lem:profiles} and~\ref{lem:adjacent-stars}: each has two edges to distinct terminals of the same color. Joining those two edges at each nonterminal gives a saturating integral optimum, contradicting minimality.

\Needspace{5\baselineskip}
\paragraph{A strongly polynomial algorithm: from large capacities to small-capacity subproblems.}
Replacing large capacities directly by unit edges can produce a graph whose size grows exponentially in the input bit length. We therefore first use strongly polynomial linear programming to obtain a real optimum and corresponding optimal dual edge lengths. We decompose the instance into at most $m$ integer-capacity subproblems sharing those optimal dual lengths. In each subproblem we set aside the integer part of each path weight and apply the construction above only to the remaining instance with small capacities. Finally we add the reserved integer flows back to their respective solutions and sum them with their multiplicities to recover an optimum on the original graph. Section~\ref{sec:preprocess} explains the construction and its correctness. Appendix~\ref{app:fast} gives the accelerated implementation that achieves $\OO(N^{9/2})$ arithmetic operations and comparisons.

\section{Preliminaries}\label{sec:prelim}

\subsection{Network model}\label{sec:network-model}

\paragraph{Multicommodity flows.}
Let the supply graph $G=(V,E)$ be a finite undirected multigraph with $n=|V|$ vertices, $m=|E|$ edges, and nonnegative edge capacities $c_e\ge0$. We allow parallel edges and self-loops. For each $v\in V$, let $\delta(v)$ be the set of edges incident to $v$. The terminal set $T=A\cup B$ consists of two disjoint nonempty sets $A,B\subseteq V$ of sizes $p=|A|$ and $q=|B|$. We call the nonterminals in $V\setminus T$ \emph{inner vertices}. The supply graph with capacities $c$ and terminal groups $A,B$ is an \emph{instance}, denoted by $(G,c;A,B)$ or simply $(G,c)$ when the groups are fixed. A loop counts twice toward the incident capacity at its vertex. Since removing a loop preserves simple paths and degree parity, we discard all loops at the outset. A \emph{multicommodity flow} $f$ routes $f_P$ units of flow along each path $P$ in a finite collection of simple paths between distinct terminals, where each $f_P$ is a nonnegative real number. The total flow on an edge $e$ is $f_e=\sum_{P\ni e}f_P$. The capacity constraints require $f_e\le c_e$ for every $e\in E$. An edge $e$ is \emph{saturated} by $f$ if $f_e=c_e$. If the endpoints of each path carrying positive flow form an edge of the demand graph $H$, we call $f$ an \emph{$H$-flow}~\cite{Sch03,Hir14}. A \emph{terminal path} is a simple path between distinct terminals with no terminal in its interior. A flow is \emph{$1/k$-integral} if each $f_P$ is a multiple of $1/k$. For nonnegative integer capacities, $(G,c)$ satisfies the \emph{inner Euler condition} if the total incident capacity $\sum_{e\in\delta(v)}c_e$ is even at every inner vertex $v\in V\setminus T$.

\paragraph{The complete bipartite metric.}
Write $\metric$ for the complete bipartite metric $d_{K_{p,q}}$. For a path $P$ with endpoints $s_P,t_P$, its unit reward and the total value of a flow are given by
\begin{equation}\label{eq:metric-reward}
 \metric(s,t)=
 \begin{cases}
 0,&s=t,\\
 2,&s\ne t\text{ in the same group},\\
 1,&s,t\text{ in different groups},
 \end{cases}
 \qquad
 \val_\metric(f)=\sum_P\metric(s_P,t_P)f_P,
\end{equation}
and we denote the maximum value over all feasible flows by $\opt_\metric(G,c)$. By the triangle inequality $\metric(s,r)+\metric(r,t)\ge\metric(s,t)$, splitting a path at an intermediate terminal cannot decrease its value. For example, if a path between two terminals in the same group passes through a terminal of the other group, the two resulting paths still earn $1+1=2$ per unit of flow. Thus terminal paths suffice when computing $\opt_\metric(G,c)$. In the unweighted maximum multicommodity flow problem with demand graph $K_p+K_q$, however, paths between groups earn zero. Splitting a same-group path at a terminal of the other group reduces its reward per unit of flow from one to zero. We therefore allow same-group paths to pass through terminals of the other group.

\paragraph{Saturated $(K_p+K_q)$-flows.}
An edge incident to at least one terminal is a \emph{terminal edge}, and an edge joining two inner vertices is an \emph{internal edge}. Write $D_t=\sum_{e\in\delta(t)}c_e$ for the total incident capacity at terminal $t$. In any feasible flow $f$, a path $P$ uses $f_P$ units of terminal capacity at each of its endpoints. Hence the total flow $\sum_P f_P$ is at most half the total terminal capacity. Write $Q=\half\sum_{t\in T}D_t$ for this \emph{upper bound on total flow}. Since the unit reward $\metric(s_P,t_P)$ is at most $2$, the total value satisfies $\val_\metric(f)\le 2Q$. Equality holds if and only if $f$ saturates every terminal edge and every path carrying positive flow is a terminal path joining two terminals in the same group. We call such a flow a \emph{saturated $(K_p+K_q)$-flow} and an instance admitting one a \emph{saturated instance}. For a direct edge $e=st$ between distinct terminals, the only terminal path using it is the path consisting of $e$ alone. In the $\metric$-weighted maximum multicommodity flow problem we may therefore route $c_e$ units of flow along this path and remove $e$. In a saturated instance, the flow saturates every terminal edge. Since a same-group terminal path cannot use a direct edge between groups, every such edge has zero capacity. We treat direct edges within a group as above. Each remaining terminal edge then joins a terminal to an inner vertex.

\paragraph{Multicommodity flow feasibility.}
In the feasibility problem, an instance specifies a nonnegative demand $r_{st}$ for each edge $st\in E(H)$ of the demand graph, in addition to the supply graph $G$ and its capacities $c$. An $H$-flow $f$ is \emph{feasible} for the instance if the total flow on paths joining $s$ to $t$ is exactly $r_{st}$ for every demand edge $st\in E(H)$. These paths may pass through other terminals. For nonnegative integer capacities and demands, the \emph{joint Euler condition} requires every vertex $v\in V$ to satisfy
\begin{equation}\label{eq:euler}
 \sum_{e\in\delta(v)}c_e+\sum_{st\in E(H):\,v\in\{s,t\}}r_{st}\equiv0\pmod2.
\end{equation}

\paragraph{Reducing prescribed demands on two triangles to a saturated multiflow.}
By Hirai's reduction~\cite[Section~2.2]{Hir12}, the demands on $H=K_3+K_3$ are feasible if and only if the following enlarged graph admits a saturated $(K_3+K_3)$-flow. For each original terminal $t$, let $R_t=\sum_{s:\,st\in E(H)}r_{st}$ be its total demand. Attach a private terminal edge $tt^+$ of capacity $R_t$ and move the terminal to the new leaf $t^+$. The original vertex $t$ becomes an inner vertex through which paths may still pass, and the joint Euler condition on the original graph becomes exactly the inner Euler condition on the enlarged graph. If the original demands are feasible, extending each path at both ends along the corresponding leaf edges gives a saturated $(K_3+K_3)$-flow in the enlarged graph. Conversely, let $t_1,t_2,t_3$ be the terminals of either demand triangle. Any saturated $(K_3+K_3)$-flow saturates their three private leaf edges, so the totals $R_{t_i}$ uniquely determine the three pairwise demands by
\begin{equation}\label{eq:degree-quota}
 r_{t_1t_2}=\half(R_{t_1}+R_{t_2}-R_{t_3})
\end{equation}
and its cyclic permutations. Removing the leaf edges gives a feasible flow in the original graph.

\subsection{The dual problem}\label{sec:dual}

By strong linear programming duality, the optimal value $\opt_\metric(G,c)$ of a $\metric$-weighted multicommodity flow equals the minimum of the following dual problem. Assign a nonnegative length $\ell_e$ to each edge $e\in E$ so that the shortest-path distance between any two terminals $s,t$ is at least $\metric(s,t)$, and minimize the weighted total length $\sum_{e\in E}c_e\ell_e$. For the complete bipartite metric $\metric=d_{K_{p,q}}$ with $p,q\ge3$, the dual admits an optimal solution satisfying $\ell_e=\half d_\Gamma(\rho(u),\rho(v))$ for each edge $e=uv\in E$. Here $\rho$ maps each vertex of the supply graph to the finite auxiliary graph $\Gamma_{p,q}$ below and fixes every terminal. We use the doubled metric $2\metric$ from now on, so the corresponding edge length is the distance $d_\Gamma(\rho(u),\rho(v))$ between the images of its endpoints.

\paragraph{The auxiliary graph $\Gamma_{p,q}$.}
For $p,q\ge3$, the auxiliary graph $\Gamma_{p,q}$ has three kinds of vertices: a single center $O$, the terminal labels $A\cup B$ (also called roots), and a midpoint $M_{ab}$ for every pair $(a,b)\in A\times B$. Each midpoint $M_{ab}$ is joined by unit-length edges to $O$, $a$, and $b$. These are all the edges of the graph (Figure~\ref{fig:metric-tree}). Write $d_\Gamma$ for its shortest-path distance. On the terminal set $A\cup B$, this distance equals $2\metric$. The remaining distances between distinct vertices are
\begin{equation}\label{eq:gamma-distances}
 d_\Gamma(O,t)=2,\qquad d_\Gamma(O,M_{ab})=1,\qquad
 d_\Gamma(t,M_{ab})=
 \begin{cases}1,&t\in\{a,b\},\\3,&t\notin\{a,b\},\end{cases}
\end{equation}
and any two distinct midpoints are at distance $2$.

\paragraph{Potentials.}
A \emph{potential} is a map $\rho:V\to V(\Gamma_{p,q})$ that fixes the terminals, so $\rho(t)=t$ for every $t\in T$~\cite{Hir12,Hir14}. Write $d_\rho(e)=d_\Gamma(\rho(u),\rho(v))$ for the length that $\rho$ assigns to an edge $e=uv\in E$ and $d_\rho(P)=\sum_{e\in P}d_\rho(e)$ for the length of a path $P$. The total cost of $\rho$ is
\begin{equation}\label{eq:potential-cost}
 \cost_c(\rho)=\sum_{e\in E}c_e\,d_\rho(e).
\end{equation}
A potential attaining the minimum total cost is called \emph{optimal}, or \emph{tight}.

\begin{theorem}[Karzanov~{\cite{Kar98a,Kar98b}}, see Hirai~{\cite[Theorem~2.1]{Hir12}}]\label{thm:gamma}
Let $(G,c;A,B)$ be an instance with nonnegative real capacities, where $G=(V,E)$, $T=A\cup B$, $|A|=p\ge3$, and $|B|=q\ge3$. Set $\metric=d_{K_{p,q}}$. Then
\begin{equation}\label{eq:metric-duality}
 2\opt_\metric(G,c)=\min_{\rho}\cost_c(\rho),
\end{equation}
where the minimum ranges over all potentials $\rho:V\to V(\Gamma_{p,q})$. Moreover, a feasible multicommodity flow $f$ and a potential $\rho$ satisfy $2\val_\metric(f)=\cost_c(\rho)$ if and only if $f$ saturates every edge $e\in E$ with $d_\rho(e)>0$ (that is, $f_e=c_e$) and every path $P$ with $f_P>0$ and endpoints $s_P,t_P$ satisfies $d_\rho(P)=2\metric(s_P,t_P)$.
\end{theorem}

We also use the same auxiliary graph when a part has fewer than three terminals. Add isolated terminals to bring each part to at least three. This leaves the primal paths unchanged. Map each added label to an original terminal of its own color, map each midpoint to the midpoint of the two image terminals, and fix $O$. This map sends adjacent labels to adjacent labels and fixes the original labels. Composing an optimal potential of the enlarged graph with this map cannot increase its cost. Thus \eqref{eq:metric-duality} holds for the smaller auxiliary graph as well.

The equality conditions in Theorem~\ref{thm:gamma} follow from the identity
\begin{equation}\label{eq:duality-gap}
 \cost_c(\rho)-2\val_\metric(f)
 =\sum_{e\in E} d_\rho(e)(c_e-f_e)
  +\sum_P f_P\bigl(d_\rho(P)-2\metric(s_P,t_P)\bigr).
\end{equation}
By the capacity constraints and the triangle inequality, every term on the right is nonnegative. Thus $2\val_\metric(f)=\cost_c(\rho)$ holds if and only if every term vanishes~\cite[Lemma~2.2]{Hir12}.

Under the convention of the preceding subsection, each terminal edge joins a terminal to an inner vertex. The \emph{central potential}, which maps all inner vertices to $O$, gives each internal edge length $0$ and each terminal edge length $d_\Gamma(t,O)=2$. Its total cost is therefore $2\sum_{t\in T}D_t=4Q$. By the saturation criterion in the preceding subsection, the instance admits a saturated $(K_p+K_q)$-flow if and only if $\opt_\metric(G,c)=2Q$, or equivalently $2\opt_\metric(G,c)=4Q$. By Theorem~\ref{thm:gamma} and the upper bound $\min_\rho\cost_c(\rho)\le4Q$ supplied by the central potential, this holds precisely when every potential $\rho$ satisfies $\cost_c(\rho)\ge4Q$. Equivalently, the central potential is optimal.

\begin{lemma}[Parity of potential costs]\label{lem:parity}
Let $(G,c;A,B)$ have $p,q\ge3$ and nonnegative integer capacities, and suppose that the instance satisfies the inner Euler condition. Then the total cost $\cost_c(\rho)$ is even for every potential $\rho:V\to V(\Gamma_{p,q})$.
\end{lemma}
\begin{proof}
Let $U$ be the set of vertices labeled by midpoints. Write $\delta(U)$ for the edges with exactly one endpoint in $U$ and $c(\delta(U))$ for their total capacity. Since $\Gamma_{p,q}$ is bipartite, the odd-length edges form $\delta(U)$. Thus $\cost_c(\rho)\equiv c(\delta(U))\equiv\sum_{v\in U}\sum_{e\in\delta(v)}c_e\pmod 2$. Every vertex in $U$ is inner and has even total incident capacity, so the cost is even. See also Hirai~\cite[Lemma~2.5]{Hir12}.
\end{proof}

Under the hypotheses of Lemma~\ref{lem:parity}, every nonoptimal potential costs at least $2$ more than the minimum.

\subsection{Instance reduction}\label{sec:instance-reduction}

To prove that every inner Eulerian instance with integer capacities and $p,q\ge3$ admits a half-integral optimum, we first reduce to graphs with unit capacities and small inner degrees.

\begin{definition}[Reduced instance]\label{def:class}
An instance $(G,c;A,B)$ with $p,q\ge3$ is \emph{reduced} if its supply graph $G$ has no loops, isolated inner vertices, or edges joining two terminals, every edge has unit capacity, and every inner vertex has degree two or four.
\end{definition}

Every inner Eulerian instance with integer capacities reduces to this form. First delete loops, zero-capacity edges, and isolated inner vertices. As in Section~\ref{sec:network-model}, send $c_e$ units of flow along each direct terminal edge $e=st$, record its reward $\metric(s,t)c_e$, and delete the edge. Replace each remaining edge by as many parallel unit edges as its capacity. Then apply Hirai's construction~\cite[Section~2.1, Figure~3]{Hir12} to replace each inner vertex of even degree greater than four by vertices of degree four. The original optimum equals the reduced optimum plus the recorded rewards. Lifting any $1/k$-integral optimum of the reduced instance and adding back the direct terminal flows gives a $1/k$-integral optimum of the original instance.

In Sections~\ref{sec:free} and~\ref{sec:norm} we prove half-integrality for reduced instances by induction on the number of inner vertices plus the number of internal edges. If no inner vertices remain, it suffices to restore the recorded single-edge flows. Otherwise, let $G-T$ be the subgraph of inner vertices and internal edges. By Section~\ref{sec:network-model}, we can attain the weighted optimum using only terminal paths with no terminal in their interior. For each component of $G-T$, retain its incident terminal edges and the full terminal set $T=A\cup B$. We can solve these subinstances separately and combine their flows.

If an inner vertex $v$ has degree two, replace its two incident edges $xv,vy$ by a unit edge $xy$ and delete $v$. This preserves the optimum. Every simple terminal path through $v$ uses the two edges consecutively, and a path using the new edge can be expanded along $x$--$v$--$y$. If $x=y$, no simple terminal path passes through $v$, and we may delete the resulting loop. After handling any new direct terminal edge as above and discarding isolated inner vertices, the induction parameter strictly decreases. To lift a $1/k$-integral flow, first restore the single-edge flow, if any, and then expand the new edge. The resulting flow is still $1/k$-integral. Thus in the induction step we may assume that $G-T$ is connected and every inner vertex has degree four.

\subsection{Vertex splitting}\label{sec:vertex-splitting}

Let $vu_1,vu_2,vu_3,vu_4$ be the four unit edges incident to an inner vertex $v$ of degree four. Its neighbors may be terminals or inner vertices and need not be distinct. The four edges admit three pairings. For example, if we pair $vu_1$ with $vu_2$ and $vu_3$ with $vu_4$, we delete $v$ and its four edges and add unit edges $u_1u_2$ and $u_3u_4$. For each new edge, record the two original edges it replaces, retaining parallel edges separately. We call this operation a \emph{vertex split}, or simply a \emph{split}, at $v$.

Given any feasible flow after a split, expand each new edge along its two original edges wherever it occurs on a path, and erase any resulting cycles. The two new edges use disjoint pairs of original edges, so the lifted flow respects the capacities. Each path retains its terminal pair, hence the flow has the same value. If the given flow is $1/k$-integral, so is its lift. It follows that a split cannot increase the optimum.

When testing whether a split preserves the optimum, include the reward from any new direct terminal edges. If a split preserves the optimum, record the rewards and remove these edges as in Section~\ref{sec:instance-reduction}, then delete loops and isolated inner vertices. The resulting instance is reduced and its induction parameter is strictly smaller. At least one inner vertex has been removed, each new internal edge replaces two original internal edges, and deleting a loop preserves even degree. Apply induction to the smaller instance, restore the single-edge flows on direct terminal edges, then expand the new edges and erase cycles. This gives a half-integral optimum of the original graph. We may therefore assume that all three splits at every inner vertex strictly decrease the optimum.

\begin{lemma}[Optimal potential labels when no split preserves the optimum]\label{lem:unsplittable-labels}
Suppose every inner vertex of a reduced instance has degree four and all three splits at each inner vertex strictly decrease the optimum. Then every optimal potential maps each inner vertex to the center $O$ or to a midpoint~$M_{ab}$.
\end{lemma}
\begin{proof}
Suppose an optimal potential maps an inner vertex $v$ of degree four to a terminal. By Hirai~\cite[Proposition~3.6]{Hir12}, some pair of incident edges at $v$ can be split off without changing the optimum. Replace that pair by a unit edge, then suppress the remaining degree-two vertex $v$ as in Section~\ref{sec:instance-reduction}. Together the two steps give one of the three splits at $v$ and preserve the optimum, a contradiction.
\end{proof}

\section{The case with a positive-length internal edge}\label{sec:free}
After the reductions in Sections~\ref{sec:instance-reduction} and~\ref{sec:vertex-splitting}, we consider a reduced instance in which the inner subgraph is connected, every inner vertex has degree four, and all three splits at every inner vertex strictly decrease the optimum. This section treats the case in which some optimal potential assigns positive length to at least one internal edge.

Fix an internal edge of positive length under an optimal potential. By Lemma~\ref{lem:unsplittable-labels}, the potential maps each inner vertex to the center or to a midpoint, so every terminal edge has length at least~$1$. A terminal path through the chosen edge contains at least two terminal edges as well as the internal edge itself, whose length is at least $1$. Its total length is therefore at least $3$. In the doubled metric, however, a cross-group path carrying positive flow in an optimum has length exactly $2$, so it cannot use this edge. By complementary slackness, every optimal flow must therefore saturate this unit edge, and all flow through it joins terminals in the same group.

This suggests cutting the network at an internal edge. Suppose that in some optimal flow all flow through the unit edge belongs to one terminal group. Choose a path carrying positive flow through the edge, delete the edge, and join each of its endpoints by a unit edge to the terminal at the far end of the chosen path. We can then cut each same-group path that used the deleted edge into two fragments and complete each fragment with a new edge. This preserves unit capacities and all inner degrees while reducing the number of internal edges by one. We can therefore obtain a half-integral optimum by induction and rejoin the path fragments across the deleted edge. If neither group can use the entire edge, on the other hand, every optimal flow must give half a unit to each group. Indeed, Section~\ref{sec:one-cut} shows that the minimum and maximum amounts one group can send through the edge in an optimum are both half-integral. If this happens on every internal edge that can have positive length, we can no longer apply induction directly at a single edge, but we now know how much flow each group must carry at every cut. We can therefore cut all these edges at once, double the capacities, and reduce each component to a $K_{2,r}$ problem admitting an integral optimum. Finally, we use the sum of the dual edge lengths to rejoin same-group fragments without backtracking and halve the flow to obtain a half-integral optimum of the original graph.

\subsection{Red and blue flow on a single positive-length edge}\label{sec:one-cut}
We call the terminal groups $A$ and $B$ red and blue, respectively, and write $W=2\opt_\metric(G,c)$ for the optimum in the doubled metric. Let $e=uv$ be a unit internal edge in an inner Eulerian instance with integer capacities. Suppose an optimal potential $\rho$ takes only center or midpoint values at inner vertices and $d_\rho(e)>0$. To reduce the size of the graph, we will delete $uv$, attach new terminal edges at $u$ and $v$, and cut each path through $uv$ into two fragments. After solving the smaller instance, we will rejoin the fragments across $uv$. We must first determine which terminals a path through $uv$ in an optimum can reach on either side. This will let us complete each fragment to a same-color path and later rejoin fragments with distinct terminal endpoints.

As explained at the start of Section~\ref{sec:free}, every optimal flow saturates $e$, and every positive-flow path through $e$ is a same-color path of length $4$ under $\rho$. If such a path starts at $s$, passes through $u$ and then $v$, and ends at $t$ of the same color, then
\begin{equation}\label{eq:geodesic-tag}
 d_\Gamma(s,\rho(u))+d_\rho(e)+d_\Gamma(\rho(v),t)=4,\qquad s\ne t.
\end{equation}
This is Hirai's geodesic criterion~\cite[(2.5)]{Hir12}. For distinct midpoints $M_{a_1b_1},M_{a_2b_2}$, his Table~1 gives the possible pairs: $(a_1,a_2)$ if $a_1\ne a_2$ and $(b_1,b_2)$ if $b_1\ne b_2$. Distinct midpoints differ in at least one index. For $O,M_{ab}$ the distances in \eqref{eq:gamma-distances} force the midpoint-side terminal to be $a$ or $b$. Any other terminal of its color is allowed on the center side. Thus for each available color the allowed pairs form the product of two disjoint terminal sets.

\looseness=-1
Because the two sets are disjoint and every such pairing is allowed, it suffices to fix one representative pair for each available color. Denote the red pair by $(a,a')$ and the blue pair by $(b,b')$ when available. For red, delete $uv$, join $u$ to $a'$ and $v$ to $a$, and use these new edges to complete the fragments of each red path through $uv$ to two red paths with distinct endpoints. Conversely, once the new edges are removed, equal amounts of red fragments whose terminals lie in the respective sets can be paired across $uv$. Erasing cycles gives paths between distinct terminals. The same holds for blue. In detail, if both colors are available, choose any $x\in[0,1]$, delete $uv$, add red edges $ua',va$ of capacity $x$ each and blue edges $ub',vb$ of capacity $1-x$ each, and omit zero-capacity edges. If only one color is available, add just its two unit edges, taking $x=1$ for red alone and $x=0$ for blue alone. Figure~\ref{fig:cut-and-rejoin} illustrates the replacement. Call the resulting instance the \emph{cut at $e$ with red share $x$}. The cuts at $x=1$ and $x=0$, when defined, are the \emph{all-red cut} and the \emph{all-blue cut}, respectively.

\begin{figure}[!htbp]
\centering
\newcommand{\cutUnitCapacity}{capacity $1$}
\newcommand{\cutEdgeInstruction}{Cut $e$ and add four terminal edges}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  redpath/.style={red!55!black,thick},bluepath/.style={blue!65!black,thick,dashed},
  pt/.style={circle,draw,fill=white,inner sep=2.4pt},term/.style={inner sep=1.8pt}]
\foreach \yc/\name in {0/top,-3.1/bot}{
  \node[pt] (u\name) at (3,\yc) {$u$}; \node[pt] (v\name) at (7,\yc) {$v$};
  \node[term] (a\name) at (1,\yc+.68) {$a$};
  \node[term] (b\name) at (1,\yc-.68) {$b$};
  \node[term] (ap\name) at (9,\yc+.68) {$a'$};
  \node[term] (bp\name) at (9,\yc-.68) {$b'$};
  \draw[redpath] (a\name)--(u\name) (v\name)--(ap\name);
  \draw[bluepath] (b\name)--(u\name) (v\name)--(bp\name);
}
\draw[thick] (utop)--node[above] {$e$, \cutUnitCapacity} (vtop);
\node at (5,-1.35) {\cutEdgeInstruction};
\draw[-{Stealth}] (5,-1.65)--(5,-2.12);
\node[term] (newa) at (4.2,-2.45) {$a'$}; \node[term] (newb) at (4.2,-3.75) {$b'$};
\node[term] (newap) at (5.8,-2.45) {$a$}; \node[term] (newbp) at (5.8,-3.75) {$b$};
\draw[redpath] (ubot)--node[above left=-1pt,font=\footnotesize] {$x$} (newa);
\draw[bluepath] (ubot)--node[below left=-1pt,font=\footnotesize] {$1-x$} (newb);
\draw[redpath] (vbot)--node[above right=-1pt,font=\footnotesize] {$x$} (newap);
\draw[bluepath] (vbot)--node[below right=-1pt,font=\footnotesize] {$1-x$} (newbp);
\end{tikzpicture}
\caption{Cutting the internal edge $uv$ when both colors are available. The outer segments represent paths, and repeated terminal labels denote the same terminal. Each end receives a red edge to the opposite red terminal and a blue edge to the opposite blue terminal. If both pure-color cuts miss the target, Lemma~\ref{lem:midpoint-reduction} forces $x=1/2$.}\label{fig:cut-and-rejoin}
\end{figure}

\begin{lemma}[Cutting a unit internal edge]\label{lem:tag}
Let $(G,c;A,B)$ be an inner Eulerian instance with integer capacities. Measure flow values and optima in the doubled metric $2\metric$, and put $W=2\opt_\metric(G,c)$. Let $e=uv$ be a unit internal edge, and let $\rho$ be an optimal potential taking only center or midpoint values at inner vertices, with $d_\rho(e)>0$. For any cut at $e$ with red share $x$, the cost of $\rho$ in the cut instance is $W+4$. An optimum in the original graph sends $x$ units of red flow through $e$ if and only if the cut instance has optimum $W+4$. Moreover, every $1/k$-integral feasible flow of value $W+4$ in the cut instance lifts to a $1/k$-integral optimum sending $x$ units of red flow through $e$ in the original graph. At $x\in\{0,1\}$ the cut instance is inner Eulerian with integer capacities and has one fewer internal edge.
\end{lemma}
\begin{proof}
When red is available, its representative pair $(a,a')$ attains equality in \eqref{eq:geodesic-tag}. Taking subpaths gives
\begin{equation}\label{eq:tag-offset}
\begin{aligned}
 d_\Gamma(\rho(u),a')&=d_\rho(e)+d_\Gamma(\rho(v),a'),\\
 d_\Gamma(\rho(v),a)&=d_\Gamma(a,\rho(u))+d_\rho(e).
\end{aligned}
\end{equation}
Both new red edges $ua',va$ have length at least $2$ under $\rho$. Adding the two identities in~\eqref{eq:tag-offset} and using~\eqref{eq:geodesic-tag} shows that their lengths sum to $4+d_\rho(e)$. The same holds for blue. Deleting the unit edge $uv$ and adding the new edges with red share $x$ therefore gives $\rho$ cost $W-d_\rho(e)+x(4+d_\rho(e))+(1-x)(4+d_\rho(e))=W+4$. When only one color is available, take $x=1$ or $x=0$ and the same calculation applies. By Theorem~\ref{thm:gamma}, the optimum after the cut is at most $W+4$.

Suppose an original optimum $f$ sends $x$ units of red flow through $e$. Since $e$ is saturated, it carries $1-x$ units of blue flow. For each positive-flow same-color path $P$ through $uv$, delete $uv$ and complete the fragments at $u$ and $v$ with new edges of that color. This gives two paths carrying $f_P$ each. The allowed terminal sets on the two sides are disjoint, so each new path has distinct endpoints of the same color. The contribution from $P$ thus increases from $4f_P$ to $8f_P$. Each new red edge carries $x$ units and each new blue edge carries $1-x$ units, respecting all capacities. Since $\sum_{P\ni e}f_P=1$, the resulting flow attains the upper bound $W+4$ given by $\rho$.

Conversely, suppose the cut instance admits a feasible flow $g$ of value $W+4$. First split its paths at any intermediate terminals. By the triangle inequality, this cannot decrease the value, and since $g$ already attains the upper bound, its value remains $W+4$. If $g$ is $1/k$-integral, it remains so after splitting. By Theorem~\ref{thm:gamma}, $g$ saturates each new edge of positive capacity, and every positive-flow path has length under $\rho$ equal to the distance between its endpoints. Take any positive-flow terminal path $Q$ using a new edge. That edge has length at least $2$, and the terminal edge at the other end has length at least $1$, so $d_\rho(Q)\ge3$. Thus $Q$ is a same-color path of length $4$. If it used two new edges, they would have the same color, but their lengths sum to $4+d_\rho(e)>4$. Hence $Q$ uses exactly one new edge.

For example, suppose $Q$ uses the red edge $ua'$ and its other terminal is $s$. By the triangle inequality, $4=d_\Gamma(s,a')\le d_\Gamma(s,\rho(u))+d_\Gamma(\rho(u),a')\le d_\rho(Q)=4$. Substituting~\eqref{eq:tag-offset} shows that $(s,a')$ satisfies~\eqref{eq:geodesic-tag}, so $s$ is an allowed red terminal on the $u$ side. The argument for $va$ or a blue edge is the same.

\Needspace{4\baselineskip}
After the new edges are removed, each path that used $ua'$ leaves a fragment from a red terminal $s$ to $u$, and each path that used $va$ leaves a fragment from $v$ to a red terminal $t$. The allowed red terminal sets on the two sides are disjoint, so any choice of one red fragment from each side joins distinct red terminals across $uv$. At each step, join the smaller of the two remaining flow amounts and carry any excess forward to the next pairing. Since the red fragments at each end carry $x$ units in total, this pairs all the red flow on both sides. Pair the blue fragments in the same way, with $1-x$ units at each end.

The two paths in the cut instance used in each pairing both had length $4$. The two new edges removed from them have the same color and lengths summing to $4+d_\rho(e)$. Restoring $e$ thus gives a walk of length $8-(4+d_\rho(e))+d_\rho(e)=4$, exactly the distance between its terminals. Hence cycle erasure removes only zero-length detours and leaves the positive-length edge $e$ in the path. The restored flow therefore sends exactly $x$ red units and $1-x$ blue units through $e$. Each unit rejoined decreases the value by $4$, so the restored flow has value $W$. If $g$ is $1/k$-integral, the amount joined at each step is a multiple of $1/k$, and the restored flow is also $1/k$-integral.

Finally, when $x\in\{0,1\}$ we delete the unit internal edge $uv$ and add one unit terminal edge at each end. This preserves integral capacities and the total incident capacity at every inner vertex, and removes one internal edge.
\end{proof}

In a reduced instance, if the all-red or the all-blue cut at $e$ attains the upper bound \mbox{$W+4$}, the resulting instance is still reduced and its induction parameter decreases by one. We can therefore apply the induction hypothesis to this instance and use Lemma~\ref{lem:tag} to recover a half-integral optimum in the original graph. The next lemma shows that if no pure-color cut at $e$ attains the upper bound $W+4$, red and blue must each carry half the flow on $e$.

\begin{lemma}[Range of red flow on a single edge]\label{lem:midpoint-reduction}
Under the hypotheses of Lemma~\ref{lem:tag}, let $I_e\subseteq[0,1]$ be the set of all amounts of red flow that optimal flows in the original graph can send through $e$. Then $I_e$ is a nonempty closed interval $[\alpha,\beta]\subseteq[0,1]$ with $\alpha,\beta\in\{0,1/2,1\}$. In particular, if no pure-color cut at $e$ attains the upper bound $W+4$, every optimal flow in the original graph sends $1/2$ unit of red flow and $1/2$ unit of blue flow through $e$.
\end{lemma}
\begin{proof}
The original graph admits an optimal flow, so $I_e$ is nonempty. If only red admits a terminal pair satisfying~\eqref{eq:geodesic-tag}, every positive-flow path through $e$ is red. Since $e$ is saturated, $I_e=\{1\}$. Similarly, if only blue admits such a pair, then $I_e=\{0\}$.

Now suppose both colors admit terminal pairs satisfying~\eqref{eq:geodesic-tag}. By Lemma~\ref{lem:tag} and Theorem~\ref{thm:gamma}, for any $x\in[0,1]$ we have $x\in I_e$ if and only if every potential $\sigma$ on the instance cut at $e$ with red share $x$ has cost at least $W+4$. For fixed $\sigma$, subtracting $W+4$ from its cost on this instance gives an affine function $c_0+sx$ of $x$. The constant term $c_0$ is the cost of $\sigma$ on the all-blue cut minus $W+4$, and the slope is
\begin{equation}\label{eq:red-share-slope}
 s=\bigl(d_\Gamma(\sigma(u),a')-d_\Gamma(\sigma(u),b')\bigr)
   +\bigl(d_\Gamma(\sigma(v),a)-d_\Gamma(\sigma(v),b)\bigr).
\end{equation}
By Lemma~\ref{lem:tag}, the all-blue cut is still inner Eulerian and has integer capacities. Applying Lemma~\ref{lem:parity} to the all-blue cut and to the original graph shows that the cost of $\sigma$ on the cut instance and the optimal potential cost $W$ in the original graph are both even. Thus $c_0$ is even. In the bipartite graph $\Gamma_{p,q}$, terminals of opposite colors are at distance $2$, so $d_\Gamma(a',b')=d_\Gamma(a,b)=2$. By the triangle inequality and bipartiteness, $d_\Gamma(\sigma(u),a')-d_\Gamma(\sigma(u),b')$ is even and has absolute value at most $2$, so it belongs to $\{0,\pm2\}$. The same holds for the difference at $v$, giving $s\in\{0,\pm2,\pm4\}$.

If $s=0$, the solution set of $c_0+sx\ge0$ in $[0,1]$ is either $[0,1]$ or empty. If $s\ne0$, then $c_0$ is even and $s\in\{\pm2,\pm4\}$, so the root $-c_0/s$ is a multiple of $1/2$. Thus whenever the solution set in $[0,1]$ is nonempty, both of its endpoints belong to $\{0,1/2,1\}$. There are only finitely many potentials, and the intersection $I_e$ of these closed intervals is nonempty. Hence $I_e=[\alpha,\beta]$ with $\alpha,\beta\in\{0,1/2,1\}$.

Finally, if $1\in I_e$, some optimal flow sends a full unit of red flow through $e$. Thus red is available and, by Lemma~\ref{lem:tag}, the all-red cut attains the upper bound $W+4$. Similarly, if $0\in I_e$, the all-blue cut attains this bound. Hence if no pure-color cut at $e$ attains the upper bound $W+4$, neither $0$ nor $1$ belongs to $I_e$. Since $I_e$ is nonempty and $\alpha,\beta\in\{0,1/2,1\}$, we must have $\alpha=\beta=1/2$. As $e$ is saturated, every optimal flow in the original graph sends $1/2$ unit of each color through $e$.
\end{proof}

\subsection{Rejoining paths after cutting several edges}\label{sec:cut-positive}
Let $E^+$ be the set of internal edges that have positive length under at least one optimal potential. By the assumption at the start of Section~\ref{sec:free}, $E^+$ is nonempty. If a pure-color cut at some $e\in E^+$ attains the upper bound $W+4$, we can apply the induction hypothesis to the smaller reduced instance and then lift its solution by Lemma~\ref{lem:tag}. Henceforth assume that no pure-color cut at any edge of $E^+$ attains this bound. By Lemma~\ref{lem:midpoint-reduction}, every optimal flow in the original graph sends $1/2$ unit of red flow and $1/2$ unit of blue flow through each $e\in E^+$.

For each $e\in E^+$, choose an optimal potential $\rho$ with $d_\rho(e)>0$, and denote the resulting finite family of potentials by $\rho_1,\ldots,\rho_J$. Delete $E^+$ from the subgraph $G-T$ induced by the inner vertices. In this section, the cut edges are the edges removed in this step. We call the resulting connected components \emph{zero-length components}. Every internal edge outside $E^+$ has length zero under every optimal potential, so the label vector $(\rho_1(v),\ldots,\rho_J(v))$ is constant on each zero-length component.

We now solve the problem separately on these zero-length components and rejoin the local fragments across $E^+$ in the original graph. Section~\ref{sec:one-cut} dealt with a single cut edge. Here a path may pass through several zero-length components in succession. Equal amounts of each color at the two ends of a cut edge ensure that there is enough flow to match across that edge. Arbitrary pairings inside the intermediate components could still form a cycle or lead back to the starting terminal. To guide the pairings, we sum the edge lengths over the chosen potentials. Then, for each color separately, we sum the distances to each terminal of that color over the same potentials. These distances define pairwise disjoint open balls around the terminals of that color. A zero-length component outside all these balls is neutral for that color. Inside a terminal's ball, we pair a boundary edge facing the terminal with one facing away. In a neutral component, we pair boundary edges leading to different terminal balls. A same-color path to be rejoined thus moves outward from its starting terminal, enters the ball of another terminal of that color either directly or through a neutral component, and moves inward to that terminal. It can neither form a cycle containing a cut edge nor return to its starting terminal.

For the chosen optimal potentials $\rho_1,\ldots,\rho_J$, let $L=4J$. Define the aggregate length of an edge $uv\in E$ and the aggregate distance from a vertex $v\in V$ to a terminal $s\in T$ by
\begin{equation}\label{eq:aggregate}
 \ell(uv)=\sum_{j=1}^J d_\Gamma(\rho_j(u),\rho_j(v)),\qquad
 D_s(v)=\sum_{j=1}^J d_\Gamma(s,\rho_j(v)).
\end{equation}
Edges within a zero-length component have length zero under $\ell$, whereas every cut edge in $E^+$ and every terminal edge have positive length. Each $D_s$ is constant on every zero-length component.

Fix a terminal group $C\in\{A,B\}$. For distinct terminals $s,t\in C$, summing the triangle inequality $d_\Gamma(s,\rho_j(v))+d_\Gamma(\rho_j(v),t)\ge4$ over $j$ gives $D_s(v)+D_t(v)\ge L$. The open balls $B_s=\{v\in V:D_s(v)<L/2\}$ for $s\in C$ are therefore pairwise disjoint. Each zero-length component $I$ lies entirely in one ball or is neutral for $C$. The \emph{$C$-boundary edges} of $I$ are the cut edges incident with $I$ and the terminal edges joining $I$ to a terminal in $C$. Let $uv$ be such an edge, with $u\in I$. If $I\subseteq B_s$, the edge \emph{faces toward $s$} when $D_s(v)=D_s(u)-\ell(uv)$ and \emph{faces away from $s$} when $D_s(v)=D_s(u)+\ell(uv)$. If $I$ is neutral, the edge \emph{leads to $B_t$} when $D_t(u)=L/2$ and $D_t(v)=L/2-\ell(uv)$ for some $t\in C$. Then $v\in B_t$, so $t$ is unique.
The two ways a geodesic passes between terminal zones are due to Karzanov~\cite{Kar94}; see Babenko and Karzanov~\cite[Lemma~2.2]{BK12}. Here each color has its own terminal set, so we verify the edge directions for the aggregate distances $D_s$.

\begin{lemma}[Rejoining same-color fragments across the cuts]\label{lem:geodesic-sewing}
Fix a terminal group $C\in\{A,B\}$ under the assumptions of this subsection, with notation as in~\eqref{eq:aggregate}. If $I\subseteq B_s$, every $C$-boundary edge of $I$ faces toward or away from $s$. If $I$ is neutral, each such edge leads to a ball. Suppose the two ends of every cut edge carry equal amounts of $C$-flow and the given local $C$-path fragments satisfy the following pairing rule. In a component in $B_s$, each fragment joins a boundary edge facing toward $s$ to one facing away. In a neutral component, each fragment joins two boundary edges leading to different balls. Then the fragments can be rejoined across the cut edges into simple paths between distinct terminals in $C$, each of aggregate length $L$. If the fragment flows are multiples of $1/k$, the resulting path flows can also be taken to be multiples of $1/k$.
\end{lemma}
\begin{proof}
We first determine the direction of a $C$-boundary edge $uv$ of $I$, with $u\in I$. If $v\in C$ and $I\subseteq B_v$, then $D_v(v)=0$ and $\ell(uv)=D_v(u)$, so the edge faces toward $v$. In all other cases, take an optimal flow in the original graph consisting of terminal paths. Some positive-flow $C$-path in it uses $uv$. For a cut edge this follows from Lemma~\ref{lem:midpoint-reduction}. For a terminal edge we have $v\in C$ and $D_v(u)\ge L/2=2J$, so the edge has length at least $2$ under some chosen potential. The optimal flow saturates this edge. A terminal path using it contains another terminal edge of length at least $1$, so a cross-group path of length $2$ cannot use it. Orient this positive-flow $C$-path $P$ from $a$ through $u,v$ to $a'$. Its length is $4$ under each chosen potential, so $\ell(P)=L$. At any vertex $w$ of $P$, the triangle inequality gives $L\le D_a(w)+D_{a'}(w)\le\ell(P[a,w])+\ell(P[w,a'])=L$. Thus $D_a(w)$ is the length already traversed and $D_{a'}(w)$ the length still to go. From $u$ to $v$ the first increases by $\ell(uv)$ and the second decreases by the same amount. If $I\subseteq B_s$ and $s\notin\{a,a'\}$, then $D_a(u)$ and $D_{a'}(u)$ are both at least $L-D_s(u)>L/2$, contradicting their sum $L$. Hence $s$ is one of $a,a'$, and $uv$ faces away from or toward $s$ accordingly. If $I$ is neutral, both $D_a(u)$ and $D_{a'}(u)$ are at least $L/2$, so each equals $L/2$ and $D_{a'}(v)=L/2-\ell(uv)$. Thus $uv$ leads to $B_{a'}$.

Match equal amounts across each cut edge, in units of $1/k$ on that grid. Starting at any cut edge, follow the matched fragments in both directions. Inside $B_s$, an outward walk strictly increases $D_s$ at each boundary edge, so it must leave the ball. On its first exit $uv$, the $C$-geodesic just identified runs from $s$ to some $t\ne s$ and satisfies $D_s(v)+D_t(v)=L$. If $D_s(v)>L/2$, the walk enters $B_t$ directly. If $D_s(v)=L/2$, then $v$ is neutral (a third terminal at distance below $L/2$ would contradict the pairwise distance bound). The incoming edge leads back to $B_s$, so the pairing rule sends the walk to a different ball. In either case, once directed inward in a ball, the walk decreases its distance to that terminal by the length of each boundary edge until it reaches the terminal. The increasing and decreasing distances telescope: the two parts and their connecting edge have total length $L$, or each part has length $L/2$ at a neutral component. These strict changes also preclude a closed walk and a repeated component. Erasing zero-length detours within components leaves same-color paths of length $L$ with the asserted denominator.
\end{proof}

We now use the label vector $(\rho_1(I),\ldots,\rho_J(I))$ of each zero-length component $I$ to determine which terminal ball contains it, if any, and which cross-group paths can pass through it. Since $G-T$ is connected and $E^+$ is nonempty, every component meets a cut edge. By Lemma~\ref{lem:midpoint-reduction}, a positive-flow same-group path from each group passes through the component. Each coordinate $\rho_j(I)$ is a vertex label in the auxiliary graph $\Gamma_{p,q}$. The label $M_{ab}$ is the intermediate vertex of the two-edge shortest path $a-M_{ab}-b$ and designates $a$ in $A$ and $b$ in $B$. Fix a terminal group $C\in\{A,B\}$. Suppose $k$ coordinates have labels of the form $M_{ab}$, of which $k_s$ designate $s\in C$. The center $O$ is at distance $2$ from $s$. Each of the other labels is at distance $1$ or $3$ according as it designates $s$ or not. Hence
\begin{equation}\label{eq:owner-distance}
 D_s(I)=2(J-k)+k_s+3(k-k_s)=2J+k-2k_s.
\end{equation}
A positive-flow $C$-path through $I$ in an optimum must have as an endpoint the terminal designated in $C$ by each such coordinate. Otherwise the distances from the two endpoints to this label would sum to $3+3=6$, exceeding the path length $4$ in that coordinate. Thus at most two terminals in $C$ are designated. Comparing~\eqref{eq:owner-distance} with the ball radius $L/2=2J$, we see that $I\subseteq B_s$ if $2k_s>k$, and that $I$ is neutral if $2k_s\le k$ for all $s\in C$.

Consider a positive-flow cross-group path from $a\in A$ to $b\in B$. It uses no cut edge and has length $2$ under each $\rho_j$, so its two terminal edges each have length $1$. The unique vertex of the auxiliary graph adjacent to both $a$ and $b$ is $M_{ab}$. Thus every coordinate of the component containing the path has the same label $M_{ab}$. Here $D_a(I)=D_b(I)=J$, the minimum aggregate distance from an inner vertex to either terminal. By Lemma~\ref{lem:geodesic-sewing}, every incident cut edge faces away from both $a$ and $b$ on the $I$ side.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=1cm,every node/.style={font=\small},
 island/.style={draw,rounded corners,fill=white,minimum width=.95cm,minimum height=.65cm},
 root/.style={circle,draw,fill=white,inner sep=2pt}]
\fill[red!5] (2,0) ellipse (2.5 and 1.3);
\fill[red!5] (8.9,0) ellipse (2.5 and 1.3);
\draw[red!45,dashed] (2,0) ellipse (2.5 and 1.3);
\draw[red!45,dashed] (8.9,0) ellipse (2.5 and 1.3);
\node[root] (s) at (0,0) {$s$};
\node[island] (i1) at (1.7,0) {$I_1$};
\node[island] (i2) at (3.5,0) {$I_2$};
\node[island] (j1) at (7.4,0) {$J_1$};
\node[island] (j2) at (9.1,0) {$J_2$};
\node[root] (t) at (10.9,0) {$t$};
\draw[-{Stealth},thick] (s)--(i1);
\draw[-{Stealth},thick] (i1)--node[above] {$D_s\uparrow$}(i2);
\draw[-{Stealth},thick] (i2)--node[above] {$\ell(e)>0$}(j1);
\draw[-{Stealth},thick] (j1)--node[above] {$D_t\downarrow$}(j2);
\draw[-{Stealth},thick] (j2)--(t);
\node at (2,-.9) {$D_s<L/2$};
\node at (8.9,-.9) {$D_t<L/2$};
\node[island] (z) at (5.45,-1.9) {$I_0$};
\draw[-{Stealth},dashed] (i2)--(z);
\draw[-{Stealth},dashed] (z)--(j1);
\node at (5.45,-2.55) {$D_s(I_0)=D_t(I_0)=L/2$};
\node at (5.45,1.8) {$\ell(e)=\sum_{j=1}^{J}d_{\rho_j}(e),\qquad \ell(E(I))=0$};
\end{tikzpicture}
\caption{After leaving $B_s$, a same-group path can enter $B_t$ directly across a cut edge or through a neutral component $I_0$. Once inside $B_t$, the path strictly decreases $D_t$ at every cut edge until it reaches $t$. Edge lengths are given by~\eqref{eq:aggregate}.}\label{fig:balls}
\end{figure}

To solve the problem separately on the components, we use the directions in Figure~\ref{fig:balls} to choose terminals for the new edges. Given red shares $(x_e)_{e\in E^+}\in[0,1]^{E^+}$, delete each cut edge $e=uv$ and add at each of $u,v$ an $A$-terminal edge of capacity $x_e$ and a $B$-terminal edge of capacity $1-x_e$. For each component $I$ and terminal group $C$, if $I$ is neutral, attach the new edge to the terminal of the ball to which the cut edge leads. If $I\subseteq B_s$, attach an edge facing toward $s$ to $s$. For edges facing away, use the other designated terminal $t\in C$ if one exists, and otherwise use one fixed terminal in $C\setminus\{s\}$. Original terminal edges keep their endpoints. All local flows below consist of terminal paths, so no positive-flow path has a terminal in its interior.

This choice of endpoints expresses the directional pairing rule of Lemma~\ref{lem:geodesic-sewing} in terms of terminal labels. If all coordinates equal $O$, two edges from the same group lead to different balls exactly when their terminal labels differ. If the coordinates of the form $M_{ab}$ designate a single terminal $r$ in $C$, then $I\subseteq B_r$. Edges facing toward $r$ have label $r$, and those facing away have other labels. If two distinct terminals $r,t$ are designated, every positive-flow $C$-path through $I$ joins $r$ to $t$. No cross-group flow passes through $I$ in this case, and every original terminal edge is saturated in an optimum, so the original $C$-terminal edges attach only to $r,t$. Each incident cut edge also carries a $C$-path between $r$ and $t$. At a neutral component the edge can therefore lead only to $B_r$ or $B_t$. At a nonneutral component its two possible labels distinguish edges facing toward the terminal of its ball from those facing away. Hence upon fixing any coordinate with label $M_{ab}$, local $A$-paths must join $a$ to $A\setminus\{a\}$ and local $B$-paths must join $b$ to $B\setminus\{b\}$. Cross-group paths are allowed only if every coordinate equals $M_{ab}$, and then only between $a$ and $b$. All the new edges then face away from the respective terminals, so cross-group paths use original terminal edges at both ends.

\begin{lemma}[A local characterization of cut-edge flows]\label{lem:free-sewing}
Given red shares $(x_e)_{e\in E^+}\in[0,1]^{E^+}$, add terminal edges to each zero-length component as above. There is an optimal flow in the original graph sending $x_e$ units of red flow through each cut edge $e$ if and only if every component admits a feasible local flow that satisfies the endpoint pairing rules and saturates all original and new terminal edges. If the local flows are $1/k$-integral, the corresponding optimal flow in the original graph can also be taken to be $1/k$-integral.
\end{lemma}
\begin{proof}
Suppose an optimum realizes the given shares. By Section~\ref{sec:network-model}, we can choose an optimum consisting of terminal paths. All optima have the same red shares by Lemma~\ref{lem:midpoint-reduction}. By Theorem~\ref{thm:gamma}, the chosen flow saturates every original terminal edge and every cut edge. The length equalities in the proof of Lemma~\ref{lem:geodesic-sewing} show that a positive-flow same-group path enters and leaves each component along edges satisfying the directional pairing rule. Deleting the cut edges and completing the fragments with the corresponding new terminal edges therefore gives local terminal paths with the required endpoint pairings. Each new edge has capacity equal to the flow of its group on the corresponding cut edge, so it too is saturated. Cross-group paths stay intact in their components.

Conversely, given such local flows, the new edges at both ends of each cut edge are saturated, so the amounts of each group match. Remove the new edges and rejoin same-group fragments by Lemma~\ref{lem:geodesic-sewing}. This gives simple paths of aggregate length $L$ between distinct terminals in the same group and preserves $1/k$-integrality. Each cross-group path joins $a$ to $b$ in a component with all coordinates equal to $M_{ab}$ and has aggregate length $2J=L/2$. The resulting flow $f$ respects capacities, saturates all original terminal edges and cut edges, and sends exactly $x_e$ red units through each cut edge $e$. These saturated edges include all edges of positive aggregate length, and each positive-flow path has length equal to the distance between its terminals under $2J\metric$. Summing~\eqref{eq:duality-gap} over $\rho_1,\ldots,\rho_J$ therefore gives
\begin{equation}\label{eq:local-flow-gap}
 J\bigl(W-2\val_\metric(f)\bigr)
 =\sum_{e\in E}\ell(e)(c_e-f_e)
 +\sum_P f_P\bigl(\ell(P)-2J\metric(s_P,t_P)\bigr)=0.
\end{equation}
Thus $2\val_\metric(f)=W$, so $f$ is optimal in the original graph.
\end{proof}

\subsection{Rounding the flow in each component after cutting}\label{sec:local-balances}
By Lemmas~\ref{lem:midpoint-reduction} and~\ref{lem:free-sewing}, the only feasible vector of red shares on the cut edges is $x^*=(1/2,\ldots,1/2)$. Cutting at these shares preserves the total capacity incident with each inner vertex. Doubling all capacities then gives unit capacity to each new terminal edge and doubles the original total at each inner vertex, so the local instances have integer capacities and are inner Eulerian. It suffices to find an integral local flow in each zero-length component that satisfies the endpoint pairing rules and saturates all terminal edges, rejoin the flows across $E^+$, and halve the flow amounts. If some coordinate of a component has auxiliary-graph label $M_{ab}$, Section~\ref{sec:cut-positive} lets us retain $a,b$ and merge each of $A\setminus\{a\}$ and $B\setminus\{b\}$ into one terminal, giving a $K_{2,2}$-metric instance. The local flow still attains its target after merging. By the Karzanov--Manoussakis integrality theorem for $K_{2,r}$~\cite[Theorem~1.2]{KM96}, an integral optimum attains the target at the doubled capacities. The remaining difficulty is a component whose coordinates all equal the center $O$. Any two distinct terminals in the same group may be paired there. Suppose that a terminal $t$ in some group $C$ accounts for half the total capacity of the boundary terminal edges of $C$. In a local flow saturating all terminal edges, every positive-flow $C$-path must then end at $t$, since each such path has at most one end at $t$ and $t$ accounts for half the total flow at the ends in that group. We can thus merge $C\setminus\{t\}$ to obtain a $K_{2,r}$-metric instance. We will use the uniqueness of $x^*$ to find such a terminal in every central component.

First choose an optimal flow $f_0$ in the original graph that leaves every internal edge outside $E^+$ unsaturated. If there are no such edges, take any optimum consisting of terminal paths. Otherwise, for each internal edge $e$ outside $E^+$, reduce its unit capacity alone to $1-\varepsilon$, where $0<\varepsilon\le1/2$. Every optimal potential in the original graph gives $e$ length zero, so its cost remains $W$. By Lemma~\ref{lem:parity}, every nonoptimal potential in the original graph costs at least $W+2$. Since the auxiliary graph $\Gamma_{p,q}$ has diameter $4$, the capacity decrease lowers its cost by at most $4\varepsilon\le2$. The optimum after the decrease is therefore still $W$ by Theorem~\ref{thm:gamma}. Choose an optimal flow $f^{(e)}$ consisting of terminal paths in this modified instance. It remains optimal in the original graph and satisfies $f^{(e)}_e\le1-\varepsilon$. Their arithmetic mean gives $f_0$, since on each such edge at least one term is strictly below capacity and all others respect capacity.

Return to the capacities before doubling and let the red-share vector $x$ vary in $[0,1]^{E^+}$. In each zero-length component $I$, the new terminal edges remain attached to the same inner vertices while their capacities depend on $x$. For each component type we give a local target cost $H_I(x)$ whose attainment is equivalent to the pairing and saturation conditions of Lemma~\ref{lem:free-sewing}. At $x^*$ the restriction of $f_0$ attains $H_I(x^*)$ and leaves every internal edge of $I$ unsaturated. By~\eqref{eq:duality-gap}, a local potential of cost $H_I(x^*)$ must then give every internal edge length zero and hence be constant on the inner vertices of the connected component $I$. Thus every local potential nonconstant on $I$ costs strictly more than the target at $x^*$. There are finitely many components and finitely many local potentials on each, and both the potential costs and $H_I(x)$ are affine functions of $x$. Hence all these strict inequalities persist in a common open neighborhood $U\subseteq(0,1)^{E^+}$ of $x^*$. By Theorem~\ref{thm:gamma}, local feasibility throughout $U$ is therefore determined by requiring each potential constant on $I$ to cost at least $H_I(x)$. We now list the constraints that hold with equality at $x^*$.

\paragraph{Central components.}

In a component labeled $O$ in every coordinate, each local path must join two distinct terminals of the same color. Let $D_C$ be the total capacity of the boundary terminal edges of color $C$, and $d_t$ the total for those representing terminal $t$. The slack of a local potential is its cost minus the target $H_I(x)$. Labeling all inner vertices by terminal $t$ of color $C$ gives slack $2(D_C-2d_t)$, a constant midpoint gives a sum of the two colors' dominance slacks with positive coefficients, and the center gives zero. The active rows are therefore spanned by the tight equations
\begin{equation}\label{eq:dominant-balance}
 2d_t-D_C=0.
\end{equation}
There is at most one independent equation per color. If two terminals each account for half the total for that color, all other terminals have zero capacity and the two left sides are negatives of each other.

\paragraph{Mixed midpoint components.}
A component with a midpoint coordinate, but not the same midpoint in every coordinate, carries no cross-group paths. Fix a midpoint coordinate. For each color $C\in\{A,B\}$, let $P_C$ be the total capacity on edges representing its designated terminal, and $F_C$ the total on edges representing the other terminals of that color. Merging the terminals within each class while keeping each edge at its original inner vertex gives a saturated $K_{2,2}$ problem. Set
\begin{equation}\label{eq:role-balances}
 r_A=P_A-F_A,\qquad r_B=P_B-F_B.
\end{equation}
The active row space is exactly the span of $r_A=0$ and $r_B=0$.

\paragraph{Constant-midpoint components.}
For a component constantly labeled $M_{ab}$, pool the designated and other-terminal classes in each color. The target cost is
\begin{equation}\label{eq:midpoint-target}
 P_A+P_B+3F_A+3F_B.
\end{equation}
At this cost the allowed pairs are the two same-color designated--other pairs and the cross pair between designated terminals. All boundary terminal edges are saturated. The eight other constant labels in the $K_{2,2}$ label graph give slack expressions
\begin{equation}\label{eq:midpoint-rows}
 \begin{gathered}
 r_A-r_B,\quad r_B-r_A,\quad r_A+r_B,\quad
 3r_A+r_B,\quad r_A+3r_B,\\
 2r_A,\quad2r_B,\quad2(r_A+r_B).
 \end{gathered}
\end{equation}
They require $r_A=r_B\ge0$. Every cut edge belongs to the other-terminal class in both colors, so its contribution to $r_A+r_B$ is $-x_e-(1-x_e)=-1$. This sum is share-independent. The active linear parts are therefore spanned by the single normalized equation $(r_A-r_B)/2=0$, even if the nonnegative sum is tight.

Now collect the equalities from all components. A nonzero direction preserving them would allow a small change in the red flows on the cut edges, contradicting uniqueness of $x^*$. This gives the rank needed for the following count.

\begin{lemma}[Counting boundary shares]\label{lem:rank}
Suppose finitely many affine inequalities on $k$ cut-edge shares have the unique feasible point $(1/2,\ldots,1/2)$. Write their active equations equivalently with integral right sides and nonzero coefficients $\pm1$, each variable occurring at most once per end of a cut edge. Then every variable occurs at both ends and every nonzero row has two entries.
\end{lemma}
\begin{proof}
The active matrix has rank $k$: a sufficiently small displacement along a nonzero kernel vector would preserve all inactive inequalities. A one-entry row would equate $\pm1/2$ to an integer. Writing $h$ for the number of nonzero rows and $z$ for the number of nonzero coefficients gives
\begin{equation}\label{eq:island-count}
 2h\le z\le2k\le2h.
\end{equation}
Equality holds throughout. Since $z=2k$, every variable occurs at both ends of its edge. Since $z=2h$, each nonzero row has exactly two entries.
\end{proof}

\begin{lemma}[Rounding on the cut components]\label{lem:full}
If $E^+\ne\varnothing$, the components admit local routings that rejoin to a half-integral optimum.
\end{lemma}
\begin{proof}
In a central or mixed component, each color equation has coefficient $\pm1$ on every incident cut-edge variable. If both colors give an equation, take their half-sum and half-difference. For original coefficients $a,b\in\{-1,1\}$ of $x_e$, exactly one of $(a+b)/2$ and $(a-b)/2$ is nonzero, and that coefficient is $\pm1$. Thus each variable occurs at most once at this end of its edge. The original boundary capacity is even, so the two constants have the same parity and the new right sides are integral. In a constant-midpoint component the same parity argument applies to $(r_A-r_B)/2=0$.

By Lemmas~\ref{lem:midpoint-reduction} and~\ref{lem:free-sewing} the only feasible vector of red flow amounts on the cut edges is $x^*$. By Lemma~\ref{lem:rank} every incident component contributes at least one equality, so in each central component some terminal $t$ satisfies \eqref{eq:dominant-balance}. Double the capacities. Each end of a cut edge now has one red and one blue unit terminal edge, and the inner degrees remain even. In a central component choose a terminal $t$ satisfying \eqref{eq:dominant-balance} and merge all other terminals of its color. Since $t$ accounts for half the capacity of that color, every positive-flow path of that color has $t$ as an end. Thus the resulting $K_{2,q'}$ problem attains its saturated target. For a mixed or constant-midpoint component use its $K_{2,2}$ target above. The Karzanov--Manoussakis integrality theorem for $K_{2,r}$~\cite[Theorem~1.2]{KM96} gives an integral optimum in each component (pad a part by unused labels if necessary). Attaining the target forces the prescribed pairings. Restore the terminal edges at their original attachment vertices, rejoin by Lemma~\ref{lem:free-sewing}, and halve the flows.
\end{proof}

\section{The case with no positive-length internal edge}\label{sec:norm}
With $E^+=\varnothing$, connectedness makes every optimal potential constant on the interior. Among the labels $M_{ab}$, choose $a,b$ of maximum terminal capacity in their groups to minimize cost. If the cost is $W$, merge each group's remaining terminals. The original optimum still attains the $M_{ab}$ bound, as does an integral $K_{2,2}$ optimum by~\cite{KM96}. Equality forces $A$-paths to end at $a$, $B$-paths at $b$, and cross paths at $a,b$, so restoring the terminals preserves rewards. Otherwise only the center is optimal by Lemma~\ref{lem:unsplittable-labels}; its length-two terminal edges are saturated by same-color paths.

\subsection{Decomposition in the presence of a bridge}\label{sec:bridge-case}
After deleting a bridge, each side can still saturate its terminal edges. Adding a terminal edge at the odd vertex restores parity; its terminal must allow the half-unit fragments to rejoin with distinct ends.

\begin{lemma}[Deleting a unit bridge]\label{lem:bridge}
If a unit internal bridge $xy$ separates the inner graph into sides $X,Y$ and the central potential is uniquely optimal, delete $xy$ and give each side its own copy of the terminal set. Each side admits a fractional same-color flow saturating all its original terminal edges.
\end{lemma}

\begin{proof}
For the side cost $w_X$ write $C_X=w_X(O)$. Extending $\rho$ by $O$ on $Y$ gives excess
\begin{equation}\label{eq:bridge-extension}
 w_X(\rho)-C_X+d_\Gamma(\rho(x),O).
\end{equation}
This is nonnegative, and at least two when $\rho(x)\ne O$ by uniqueness and parity. Since \mbox{$d_\Gamma(\rho(x),O)\le2$}, we have $w_X(\rho)\ge C_X$. Duality gives saturation on each side.
\end{proof}

To apply induction on $X$, we must restore even degree at $x$. To which terminal $t$ can we add a unit edge $xt$ and still saturate all terminal edges by same-color paths? The saturation target rises from $C_X$ to $C_X+2$. If some optimal potential on $X$ has $\rho(x)=t$, the new edge has length $0$ under that potential. Its cost remains $C_X$, ruling out saturation. Call such a root $t$ \emph{tight at $x$}. For each tight root $r$, choose an optimal potential $\rho_r$ on $X$ with $\rho_r(x)=r$.

Conversely, let $t$ be nontight. A new edge of length at least $2$ already covers the increase in the target. If its length is $1$, then $x$ has a midpoint label, so the parity calculation in the proof of Lemma~\ref{lem:parity} gives old slack at least $1$. If its length is $0$, then $\rho(x)=t$. The old slack is even and, since $t$ is nontight, at least $2$. Thus augmentation preserves saturation exactly at the nontight roots.

If the tight roots all have one color, any root of the other color is available. To prove this, we combine the potentials for two tight roots into an optimal potential whose label at $x$ is the meet of the two roots. Order the labels by $\xi\preceq\eta$ when $\xi$ lies on a shortest path from $O$ to $\eta$, and write $\meet$ for their greatest lower bound. Let $\eta'$ be the greatest label below $\eta$ sharing an upper bound with $\xi$. Define $\xi\joinL\eta$ as the least upper bound of $\xi,\eta'$, and set $\xi\joinR\eta=\eta\joinL\xi$.

\begin{lemma}[Submodularity of distance on the label graph]\label{lem:center}
For any four labels {\thinmuskip=2mu minus 1mu\thickmuskip=4mu minus 1mu $\xi,\zeta,\xi',\zeta'\in V(\Gamma_{p,q})$},
\begin{equation}\label{eq:center-edge}
 2d_\Gamma(\xi,\zeta)+2d_\Gamma(\xi',\zeta')
 \ge 2d_\Gamma(\xi\meet\xi',\zeta\meet\zeta')
 +d_\Gamma(\xi\joinL\xi',\zeta\joinL\zeta')
 +d_\Gamma(\xi\joinR\xi',\zeta\joinR\zeta').
\end{equation}
In particular, on any real-capacity instance, the meet of two optimal potentials is optimal.
\end{lemma}

\begin{proof}
The ordered labels form Hirai's rank-two polar space $S_{p,q}$~\cite[Example~2]{Hir18}. View $M_{ab}=(a,b)$ as a grid point and the roots $(a,0),(0,b)$ as its row and column. Inclusion places $O=(0,0)$ at the bottom and each point below its row and column. Its graph distance is submodular on $S_{p,q}^2$~\cite[Proposition~4]{Hir18}. On this product the operations $\meet,\joinL,\joinR$ act coordinatewise. Hirai's half-sum formula~\cite[Theorem~3.2]{Hir18}, applied to $(\xi,\zeta)$ and $(\xi',\zeta')$ and multiplied by two, is \eqref{eq:center-edge}. Fix a constant $c_0$ and put $\mathcal F=\cost_c-c_0$. Weighting the inequality by capacities and summing gives
\begin{equation}\label{eq:exterior-submod}
 \mathcal F(\rho)+\mathcal F(\sigma)\ge
 \mathcal F(\rho\meet\sigma)
 +\half\mathcal F(\rho\joinL\sigma)+\half\mathcal F(\rho\joinR\sigma).
\end{equation}
Take $c_0$ to be the minimum potential cost. Every term on the right is nonnegative, so if both potentials on the left minimize cost, their meet does too.
\end{proof}

Suppose two tight roots $r,b$ at $x$ have opposite colors. By Lemma~\ref{lem:center}, $\rho_r\meet\rho_b$ is optimal and assigns the corresponding midpoint label to $x$. Since $x$ is the only odd inner vertex, this potential has odd cost, whereas the optimum $C_X$ is even. Hence the tight roots on this side have one color.

\emph{Closing one side.} Tight roots also restrict which terminals the paths of a saturating flow can reach. When a side has at least two tight roots, these restrictions let us join the fragments on that side without using the bridge $xy$.

With exactly two tight roots, augment at a third root of their color (each group has at least three). Induction gives a half-integral saturating flow. For either tight root $r$, $\rho_r$ gives the new edge length $4$ while the target rises by $2$, so its cost exceeds the new target by $2$. A path using the new edge whose other endpoint differs from $r$ has length at least $4+4=8$ for reward $4$. By \eqref{eq:duality-gap} such paths carry at most $2/4=1/2$. The edge carries one unit, and at least half reaches each tight root, so each receives exactly half. Remove the edge and join the fragments.

With three or more tight roots, choose three red ones by symmetry. We cut along a boundary carrying only blue flow to use induction outside and construct a half-integral saturating flow inside. Sum the three potentials' edge lengths and let $I$ be the component of $x$ among the zero-length internal edges. Each $\rho_r$ labels all of $I$ by $r$. In a saturating flow, a red path through $I$ would need all three roots as endpoints. Thus only blue flow crosses the boundary, saturating every internal boundary edge since some $\rho_r$ gives it positive length. A blue path meets $I$ in one segment, since an excursion has positive length under some potential that labels its ends alike.

Let a blue path from $i_e$ to $t$ enter $I$ along $e=uv$, with $u\notin I$, $v\in I$. From $i_e$ to $v$ it has length~$2$ under each selected potential $\rho$. Writing $\lambda_e=d_\rho(uv)$ gives
\begin{equation}\label{eq:bridge-roles}
 d_\Gamma(i_e,\rho(u))=2-\lambda_e,\qquad
 d_\Gamma(t,\rho(u))=2+\lambda_e.
\end{equation}
For some $\rho$, $\lambda_e>0$. By \eqref{eq:bridge-roles}, $i_e$ is then the only blue terminal within distance less than $2$ of $\rho(u)$, since distinct blue terminals are $4$ apart. Choose any blue $j_e\ne i_e$. For each potential, $4-d_\Gamma(i_e,\rho(u))\le d_\Gamma(j_e,\rho(u))\le2+\lambda_e$ by the triangle inequalities, with equal bounds by \eqref{eq:bridge-roles}. Replace $uv$ by $uj_e$ outside and $vi_e$ inside. The cut flow saturates the exterior terminal edges and attains all three bounds. For $\lambda_e>0$, $uj_e$ is longer than $2$ and every new edge has length at~least~$2$. Thus in any optimal exterior flow a path using $uj_e$ with positive flow ends at $i_e$ and uses no other new edge. Removing $I$ preserves exterior inner degrees and reduces size, so induction gives a half-integral saturating flow.

Inside $I$, double capacities to restore even degree at $x$. Fractional saturation makes the minimum cut capacity separating any terminal from all other terminals equal to its total incident capacity. Lov\'asz--Cherkassky~\cite{Lov76,Che77} gives an integral free blue flow of value half the sum of these capacities. Halve it and rejoin the fragments. The exterior fragment at $vi_e$ ends at $i_e$, so each interior path keeps its distinct blue endpoints.

\emph{Rejoining the sides.} Suppose both half-unit fragments left by removing one side's new edge end at $j$, nontight on the other side. Augment there at $j$ and apply induction. Removing that edge leaves two fragments ending at terminals of the same color as $j$ and distinct from it, so they pair across the bridge with the two ending at $j$.

Close both sides independently if each has at least two tight roots. Otherwise start on a side $X$ with at most one, taking the smaller if both qualify. Augment $X$ at a nontight root of a color absent among the tight roots on $Y$. Apply induction and remove the new edge. A shared endpoint $j$ is nontight on $Y$, so the preceding argument applies. Distinct endpoints join on $X$. Then close $Y$ independently if possible. Otherwise augment $Y$ at a nontight root of a color absent among the tight roots on $X$. Distinct endpoints join locally. For a shared endpoint $j'$, solve $X$ again with the new edge at $j'$. Each augmented instance is smaller and inner Eulerian. Starting on the smaller side limits any second solve to it (Lemma~\ref{lem:rec-cost}).

\subsection{Terminal edges in the bridgeless case}\label{sec:finish}

We show that each inner vertex has exactly two terminal edges to distinct terminals of one color. Routing one unit between them through each vertex saturates all terminal edges and attains $W$. Pairing those two edges at any inner vertex preserves this optimum, contrary to strict loss.

At a sole inner vertex, changing $O$ to $s\in C$ adds $2(D_C-2D_s)$, where $D_C$ is the group's terminal capacity. Unique optimality would require at least three edges of each color at a vertex of degree four. A repeated neighbor also gives a lossless split. Pair its two edges separately with the other two and extend any split potential by its label at equal cost. Hence neighbors are distinct. The bridgeless interior now has minimum degree at least two, leaving at most two terminal edges per vertex. If their colors differed, the corresponding midpoint could replace $O$ at equal cost.

To exclude vertices with zero or one terminal edge, we bound the total loss at one vertex.

\Needspace{7\baselineskip}
\begin{lemma}[Total loss of the three splits]\label{lem:split-loss}
Let the terminal rewards be distances in a metric $w$ of diameter at most $1$. At a nonterminal $v$ with four incident edges of capacity $b$, each of the three pairings replaces each pair by one edge of capacity $b$. If $\ell_i$ is the resulting decrease in optimal weighted flow value for pairing $i$, then
\begin{equation}\label{eq:split-loss-sum}
 \ell_1+\ell_2+\ell_3\le 2b.
\end{equation}
\end{lemma}

\begin{proof}
If $b=0$, all three losses vanish. Otherwise scale to $b=1$ and number the four incidences at $v$ from $1$ to $4$. A path using incidences $i$ and $j$ makes the turn $ij$. In an optimal flow, the amounts using these pairs form a fractional matching. By Balinski's characterization of fractional matching vertices~\cite{Bal65}, its extreme points are the empty matching, one or two disjoint unit edges, and a half-unit triangle. Divide the actual fragments proportionally among these extreme points, so re-pairing them separately preserves capacities. One edge is retained by one split, losing at most two in all. For two edges $ab,cd$, the other two pairings collect rewards whose sum is at least $w(a,b)+w(c,d)$ by the triangle inequalities, again giving total loss at most two.

For a half-triangle with turns $12:(a,b)$, $13:(c,d)$, $23:(e,f)$, let $T=w(a,b)+w(c,d)+w(e,f)\le\nobreak 3$ and let $L$ be the perimeter of $a,c,e,b,d,f,a$. The three antipodal distances sum to $T\le3L/2$. The three splits can use $\{ab,ce,df\}$, $\{cd,af,be\}$ and $\{ef,bd,ac\}$ at half weight. Their total reward is $(T+L)/2$, so total loss is at most $T-L/2\le2$. Scale back to $b$.
\end{proof}

At unit capacities and reward $\metric/2$, parity makes each strictly positive loss a multiple of $1/2$. The only triples up to order are $(1/2,1/2,1/2)$ and $(1,1/2,1/2)$. Lemma~\ref{lem:one-terminal-loss} excludes the latter at a vertex with one terminal edge. By Theorem~\ref{thm:gamma} every split has an optimal potential, and on the original graph every noncentral potential costs at least $W+2$.

\begin{lemma}[Every inner vertex has a terminal neighbor]\label{lem:unarmed}
Every inner vertex in the bridgeless unique-center branch with all three pairings strict is incident to a terminal edge.
\end{lemma}

\begin{proof}
Suppose all four edges are internal. Lowering their common capacity to $3/4$ preserves saturation: for fixed neighbors the minimum incident length sum is at most eight (choose $O$), and every noncentral potential has slack at least two. If saturation persisted at $b<3/4$, Lemma~\ref{lem:split-loss} with reward $\metric/2$ would bound the three losses there by $2b<3/2$ in total. Each split flow lifts to the same pairing at unit capacities. The unsplit optima agree, so one original loss is below $1/2$, hence zero by parity.

Finiteness of the potentials therefore forces a noncentral one to tie the center at $3/4$. Its original slack of at least two forces incident length sum eight even after minimizing at the vertex. Choosing $O$ gives eight only if all four neighbors are roots. No root can occupy more than half the incidences of its color, since choosing it would improve on $O$. Thus each color occurs at two distinct roots, or all four incidences have one color with multiplicities at most two. Positive-flow paths are geodesic under this potential, so pairing fragments at distinct same-color roots preserves reward.
\end{proof}

By Lemma~\ref{lem:unarmed} each inner vertex has a terminal edge, hence internal degree at most three. Its deletion leaves the interior connected, since bridgelessness requires two edges back from each component. As $E^+=\varnothing$, reducing capacities and averaging as in Section~\ref{sec:local-balances} gives an optimal flow with slack on every internal edge. In Lemma~\ref{lem:profiles} a surviving internal path between differently labeled neighbors therefore contains a positive-length edge unsaturated by this flow.

Suppose $vs$ is the only terminal edge at $v$, with $s$ red by symmetry. For each inner neighbor $w$, pair $vw$ with $vs$. By Lemma~\ref{lem:profiles} we can choose optimal potentials for these splits that label each corresponding $w$ by $s$ and the other two neighbors by the same terminal. For some $w$ that terminal is red, contrary to Lemma~\ref{lem:adjacent-stars}. This leaves exactly two terminal edges at each inner vertex, as required.

This exhausts the induction: Section~\ref{sec:free} handles $E^+\ne\varnothing$, and the midpoint, bridge and bridgeless cases exhaust $E^+=\varnothing$. Lifting by Sections~\ref{sec:instance-reduction}--\ref{sec:vertex-splitting} gives the half-integral optimum on the original inner Eulerian instance.

\begin{corollary}[Half-integrality of saturated $(K_p+K_q)$-flows]\label{thm:saturated}
For $p,q\ge3$, an inner Eulerian integer-capacity instance admitting a fractional saturated $(K_p+K_q)$-flow admits a half-integral saturated one. Its paths ending at each terminal $t$ carry $D_t$ units in total.
\end{corollary}

\begin{proof}
The given saturated flow attains the value bound $2Q$. Hence a half-integral optimum on the original graph has value $2Q$ and is saturated by the equality criterion in Section~\ref{sec:network-model}.
\end{proof}

\section{The exact fractionality classification}\label{sec:classification}
Sections~\ref{sec:free} and~\ref{sec:norm} show that every inner Eulerian instance with $p,q\ge 3$ admits a half-integral optimal flow. Doubling the capacities and then halving the resulting flow gives a quarter-integral optimum for arbitrary integer capacities. The classical lower bound for prescribed demands on two triangles gives sharpness in both cases, completing the proof of Theorem~\ref{thm:classification}. We then settle the cases $\min(p,q)\le 2$. Finally, the private-leaf reduction gives Corollary~\ref{cor:karzanov} for prescribed demands on two triangles, and Hirai's transfer theorem gives Corollary~\ref{cor:same-color} for unweighted maximum multicommodity flow on $K_p+K_q$, completing the classification in Table~\ref{tab:history}.

\subsection{Sharpness of the fractionality bounds for $p,q\ge 3$}
For prescribed demands on two triangles, the fractionality for arbitrary integer capacities is known to be at least $4$~\cite[p.~1275]{Sch03}. Hirai's denominator-preserving reduction~\cite[Section~2.2]{Hir12} carries this lower bound over to the $d_{K_{3,3}}$-weighted problem. Hirai's six-leaf unit star has one inner vertex of degree six and admits no integral optimum~\cite[Section~1, before Theorem~1.4]{Hir12}, giving the inner Eulerian lower bound of two. Adding isolated terminals extends both bounds to all $p,q\ge3$. Together with the upper bounds above, this proves Theorem~\ref{thm:classification}.

Figure~\ref{fig:nine-edge-tree} illustrates how quarter units arise in an optimal flow on a unit-capacity tree.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.75cm,y=.75cm,every node/.style={font=\small},
 rootA/.style={circle,draw=red!65!black,fill=red!7,inner sep=2pt},
 rootB/.style={circle,draw=blue!65!black,fill=blue!7,inner sep=2pt},
 pt/.style={circle,fill=black,inner sep=1.5pt}]
\node[pt,label=right:$o$] (o) at (2,.15) {};
\node[pt,label=right:$u_1$] (u1) at (2,1.65) {};
\node[pt,label=above:$u_2$] (u2) at (.65,-.85) {};
\node[pt,label=above:$u_3$] (u3) at (3.35,-.85) {};
\node[rootA] (ta1) at (1.05,2.45) {$a_1$};\node[rootB] (tb1) at (2.95,2.45) {$b_1$};
\node[rootA] (ta2) at (-.2,-1.65) {$a_2$};\node[rootB] (tb2) at (1.35,-1.65) {$b_2$};
\node[rootA] (ta3) at (2.65,-1.65) {$a_3$};\node[rootB] (tb3) at (4.2,-1.65) {$b_3$};
\foreach \i in {1,2,3}{\draw (o)--(u\i)--(ta\i);\draw (u\i)--(tb\i);}
\node at (2,-2.5) {$f_{a_i b_i}=\tfrac12,\quad f_{a_i a_j}=f_{b_i b_j}=\tfrac14\ (i<j)$};
\end{tikzpicture}
\caption{In the optimal flow shown on this nine-edge tree, half a unit joins each $a_i$ to $b_i$. The remaining half unit at each terminal goes through $u_i o$ to terminals in its own group. With three terminals per group, these endpoint totals force a quarter unit on each pair.}\label{fig:nine-edge-tree}
\end{figure}

\subsection{Fractionality when $\min(p,q)\le 2$}\label{sec:small-parts}
Karzanov and Manoussakis~\cite[Theorem~1.2]{KM96} give an integral inner Eulerian optimum for $K_{2,r}$. An isolated terminal pads a singleton part, and doubling gives the general denominator two. It remains to determine which cases admit an integral optimum for every choice of integer capacities.

$K_{1,1}$ is ordinary maximum flow. The $K_{1,2}$ metric is the distance on the path $0,1,2$, so Hirai's integrality result for path metrics~\cite[Corollary~4.8]{Hir13} gives an integral optimum for arbitrary integer capacities. Hirai also notes the reduction to minimum-cost circulation. For this three-vertex path, replace each supply edge by two opposite zero-cost arcs of its capacity. Join a new vertex $o$ to each terminal $t$ by arcs $ot,to$ of costs $\phi(t),-\phi(t)$ and capacity $\sum_e c_e$, where $\phi(t)$ is its coordinate. Orient each path toward its higher-coordinate endpoint. Closing it through $o$ costs minus its reward. Conversely, cancel opposite arc flows in a minimum-cost circulation and decompose it into simple directed cycles. Optimality rules out positive-cost cycles, and zero-cost cycles may be discarded. Each remaining cycle passes through $o$. Deleting $o$ leaves a path from a terminal of lower coordinate to one of higher coordinate.

For $K_{1,q}$, $q\ge3$, the three-leaf unit star of~\cite[Figure~1]{KM96} with all leaves in the larger part forces $1/2$ on each pair by the three leaf equations. For $K_{2,2}$ use the classical unit four-cycle with unit demands on opposite pairs~\cite[Figure~9.5]{Sch17}. Attach one unit terminal leaf at each corner, giving opposite leaves the same color. The fractional routing attains reward four. Equality requires all four leaf edges to be saturated by same-color paths, so an integral optimum would route both opposite pairs integrally, which the four-cycle forbids. Isolated terminals extend these lower bounds to all remaining small-part cases in Table~\ref{tab:history}.

\subsection{Fractionality for prescribed demands on two triangles}\label{sec:two-triangle-demands}
\begin{proof}[Proof of Corollary~\ref{cor:karzanov}]
For a feasible instance satisfying the joint Euler condition, the reduction in Section~\ref{sec:network-model} gives an inner Eulerian instance admitting a saturated $(K_3+K_3)$-flow. Corollary~\ref{thm:saturated} gives a half-integral saturated flow, and deleting the leaf edges yields a half-integral routing of the prescribed demands by~\eqref{eq:degree-quota}. For arbitrary integer capacities and demands, double both and halve the resulting routing to obtain a quarter-integral one.

For general integer data the fractionality is at least $4$, as recalled by Hirai~\cite[Section~1]{Hir12} from Schrijver~\cite[p.~1275]{Sch03}. In particular, some feasible integer instance admits no half-integral routing. Doubling its capacities and demands gives a joint-Euler instance with no integral routing, since halving such a routing would solve the original instance. This gives the matching lower bound of $2$ under the joint Euler condition.
\end{proof}

For a clique on four terminals, the totals $(1,1,1,1)$ allow both pairings $12+34$ and $13+24$, so the leaf capacities no longer determine the demands. In fact, $K_4+K_3$ contains a three-edge matching and has unbounded prescribed-demand fractionality~\cite{Lom85}.

\subsection{Fractionality of unweighted maximum multiflows for two disjoint cliques}
\begin{proof}[Proof of Corollary~\ref{cor:same-color}]
The maximal independent sets of $H=K_p+K_q$ are the edges of $K_{p,q}$. Any three pairwise intersecting edges of this bipartite graph share an endpoint, so $H$ has property P. Hirai's construction~\cite[Section~7.1]{Hir14} assigns this demand graph a terminal metric proportional to $d_{K_{p,q}}$. Applying his transfer theorem~\cite[Theorem~7.5(1)]{Hir14} to Theorem~\ref{thm:classification} with $k=2$ yields the inner Eulerian upper bound of $2$. Doubling capacities gives the general upper bound of $4$.

Dual fractionality is the least positive integer $k$ such that every instance has optimal dual edge lengths in multiples of $1/k$. For $p,q\ge3$, Karzanov's example on $K_p+K_q$ has dual fractionality $4$, which gives the same lower bound for unweighted packing with integer capacities by his primal--dual inequality~\cite[p.~306 and Statement~1.2]{Kar89}. If every inner Eulerian instance had an integral optimum, doubling the capacities and halving the resulting flow would give a half-integral optimum for every integer instance, contradicting the lower bound of $4$.
\end{proof}

\section{A strongly polynomial algorithm for optimal multiflows}\label{sec:preprocess}

Theorem~\ref{thm:general-algorithm} requires an optimum with the stated denominator even when large capacities make unit expansion too costly. Handle loops, zero-capacity edges and direct terminal flows as in Section~\ref{sec:instance-reduction}. For $K_{1,1}$ and $K_{1,2}$ (up to exchanging the groups), minimum-cost circulation gives an integral optimum (Section~\ref{sec:small-parts}, Theorem~\ref{thm:fast-total}). Otherwise work with inner Eulerian capacities, doubling general capacities first and halving the output. Isolated terminals pad small groups for dual queries on $\Gamma_{p,q}$ with $p,q\ge3$. Routing uses the original groups to retain the integral branch when $\min(p,q)\le2$. If these reductions leave no edges, the recorded direct flows already give the optimum.

\subsection{Decomposing a large-capacity instance into bounded-capacity subproblems}
Hirai~\cite[Section~5.4.2]{Hir14} uses value-preserving splits to reduce large edge capacities. Here we decompose the capacity vector on the original graph. Write $W(c)=2\opt_\metric(G,c)$. Lemma~\ref{lem:raw-stock} gives an optimal path flow $f$ and optimal lengths $\ell$ for the doubled rewards. Let $\chi_P$ indicate the edges of path $P$ and $u_e$ the unit vector of edge $e$. Positive-length edges are saturated, so
\begin{equation}\label{eq:capacity-rays}
 c=\sum_{P} f_P\chi_P+\sum_{e:\,\ell_e=0}\frac{c_e-f_e}{2}\,(2u_e).
\end{equation}
A path uses two edges at each inner vertex it visits, and $2u_e$ adds two units at each endpoint. Both vectors thus have even inner degrees. The usual proof of the conic Carath\'eodory theorem eliminates linear dependencies until at most $m$ linearly independent vectors remain. For any capacity $c'$ in their cone, each used path earns its $\ell$-length and unused capacity has length zero. The resulting flow attains the dual bound $\ell\cdot c'$, so $W$ is linear on the cone. This cone has a unimodular subdivision in the lattice of capacities with even inner degrees~\cite[Corollary~2.73]{BG09}. In each subcone, the first nonzero lattice points on its rays extend to a lattice basis, so $c$ has nonnegative integer coordinates in a subcone containing it. Lemma~\ref{lem:cone-decomp} computes the corresponding capacities $c_i$ and positive multiplicities $z_i$, giving
\begin{equation}\label{eq:common-cone}
 c=\sum_{i=1}^h z_i c_i,\qquad W(c)=\sum_{i=1}^h z_i W(c_i),\qquad h\le m .
\end{equation}
Solving each $c_i$ once and adding the optimal flows with these multiplicities gives an optimum for the original graph.

Each $c_i$ lies in the cone above, so its path coefficients give an optimum on at most $m$ paths. Set aside their integer parts and subtract the reserved loads from the capacities. Every residual edge load is then below $m$. Round it up to the least integer of the same parity as the residual capacity, at most $m+1$. On positive-length edges the load still equals the integer residual capacity. Thus only zero-length edges lose unused capacity, in even amounts, preserving both optimality and even inner degrees.

\subsection{Reduction and path recovery for bounded capacities}\label{sec:degree}
Direct unit expansion can still produce $O(m^2)$ edges. Lemma~\ref{lem:bounded-query} groups terminal pairs into $O(\log(p+q))$ directed classes in which every source--sink pair has the same reward. Within each class, Lemma~\ref{lem:unit-size} re-pairs fully loaded unit edges into chains and uses a degree-four vertex for each remaining turn, the pair of incident edges used by a path at a vertex. Re-pairing preserves the reward, so the resulting unit graph of size $\OO(N)$ realizes the known optimal value. Conversely, contracting the local replacements and expanding chains lifts each feasible flow to one on the same denominator grid with at least the same value. The two optima therefore agree.

At unit capacities the doubled optimum is an integer by Theorem~\ref{thm:gamma}, so Lemma~\ref{lem:bounded-query} with error below $1/2$ resolves each split or single-edge cut by value comparison. Simultaneous cuts and bridge augmentations use the potentials of Lemma~\ref{lem:cover-query}, with path recovery as in Sections~\ref{sec:vertex-splitting}--\ref{sec:norm}. A $K_{2,r}$ or one-color subproblem has an integral optimum~\cite{KM96,Lov76,Che77}. Its turns at a four-valent vertex extend to a pairing of all four edges, so testing the three pairings finds a value-preserving split. Section~\ref{sec:finish} excludes the remaining bridgeless case.

Under the original rewards $\metric$, each unit earns at most two. The known residual optimum uses at most $m$ paths carrying less than one unit each, so its value is below $2m$. Each positive half-integral path contributes at least $1/2$, giving $O(1+m)$ paths per $c_i$ including reserves. Restore the reserves, sum as in \eqref{eq:common-cone}, and add back direct terminal flows on the original scale. With $h\le m$ and at most $m$ direct edges this gives $O((1+m)^2)$ weighted paths in total. The dual lengths for $\metric$ are $\ell/2$. Give loops length zero and direct terminal edges their reward. On other deleted zero-capacity edges, length two covers any terminal distance at zero cost. Splitting a path at intermediate terminals and summing the segment bounds covers its endpoint distance by the triangle inequality. Appendix~\ref{app:fast} gives the operation and bit bounds.

\subsection{Feasibility and routing for prescribed demands on $K_3+K_3$}\label{sec:six-call}
An $O(n)$ scan retains only edge endpoints and the six terminals, at most $2m+6$ original vertices. Attach the six private leaves and apply the algorithm of Theorem~\ref{thm:general-algorithm}. By Section~\ref{sec:network-model}, the demands are feasible exactly when the optimum reaches $2Q=\sum_tR_t$. At equality, deleting the leaf edges recovers the demands by \eqref{eq:degree-quota} and preserves the denominator. Orient each commodity flow, cancel opposite flows and remove cycles. Extract each path with the smallest flow on its arcs. This exhausts an arc and preserves the denominator, giving at most $6(2m)$ paths for six commodities on at most $2m$ arcs each. The augmented call takes $\OO((m+1)^{9/2})$ operations. Its $O((1+m)^2)$ paths each have length $O(m+1)$, so recovery takes $O((m+1)^3)$ operations.

\section{Conclusion}\label{sec:conclusion}

For complete bipartite metrics, a failed split forces half-unit color shares on the positive-length edges that resist single-color cuts. When the internal lengths vanish, bridge decomposition and the comparison of neighboring splits finish the construction. The same denominator bound recovers prescribed demands on two triangles.

Hirai~\cite{Hir14} characterized the weights of finite fractionality. For maximum multiflows with integer capacities, Karzanov conjectured that the only finite fractionalities for unweighted demand graphs are $1,2,4$~\cite{Kar91,Hir14}. Hirai made the same prediction for general terminal weights~\cite[Conjecture~1.4(2)]{Hir14}. Which weights give each value?

\appendix
\section{A counterexample to Vanetik's Claim 3.2 on two disjoint cliques}\label{app:packing-augmentation}

Vanetik~\cite[p.~532, Claim~3.2]{Van12} assigns unit rewards $1$ within groups and $1/2$ across groups. Write $\Theta(h)$ for total reward, $h[X]$ for flow with both ends in $X\subseteq T$, and $\lambda(X)$ for the minimum cut capacity separating $X$ from $T\setminus X$. Put $\beta(X)=(\sum_{t\in X}\lambda(\{t\})-\lambda(X))/2$. For the networks below, if an integral flow $h$ on terminal paths has $h[X]<\beta(X)$ for some maximal independent set $X$, the claim gives another such flow $h'$ satisfying
\begin{equation}\label{eq:vanetik-gain}
 \Theta(h')\ge \Theta(h)+\tfrac12\bigl(\beta(X)-h[X]\bigr).
\end{equation}

For $K_p+K_q$, $p,q\ge3$, the maximal independent sets are cross pairs. They distinguish any two terminals by membership (Vanetik's simplicity condition). Three pairwise intersecting pairs have the same intersection (property P, her $K$ condition). Figure~\ref{fig:seven-edge} shows the case $p=q=3$. Use two parallel unit edges $a_1v$, the unit edges $vb_1,vb_2$, and the unit chain $b_2a_2b_3a_3$. Attach each extra red or blue terminal by a unit edge to $b_2$ or $a_2$, respectively. This supply is connected, has no demand edge, and its sole inner vertex $v$ has degree four.

Route one unit along $b_1vb_2$ and each direct terminal edge. All paths are simple terminal paths. Putting $v$ at $a_1$ gives $d_{K_{p,q}}/2$ lengths zero on the parallel edges and $1/2$ elsewhere. The dual cost equals the reward $(p+q-1)/2$, in particular $5/2$ on the seven-edge supply. For $X=\{a_1,b_1\}$ the singleton cuts have values $2,1$ by two disjoint exits from $a_1$ and the sole edge at $b_1$. Removing $vb_2$ separates $X$, giving $\beta(X)=1$ and $h[X]=0$. Inequality~\eqref{eq:vanetik-gain} thus requires $1/2$ more than the optimum.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,term/.style={circle,draw,fill=white,inner sep=3pt},every node/.style={font=\small}]
\draw[rounded corners,fill=black!4,dashed] (-.65,-1.0) rectangle (3.25,1.1);
\node[term] (a1) at (0,.5) {$a_1$};
\node[term] (b1) at (1.5,-.5) {$b_1$};
\node[circle,fill,inner sep=2pt,label=above:$v$] (v) at (2.6,.5) {};
\node[term] (b2) at (4.25,.5) {$b_2$};
\node[term] (a2) at (5.95,.5) {$a_2$};
\node[term] (b3) at (7.65,.5) {$b_3$};
\node[term] (a3) at (9.35,.5) {$a_3$};
\draw (a1) to[bend left=18] (v); \draw (a1) to[bend right=18] (v);
\draw[very thick] (b1)--(v)--(b2);
\draw (b2)--(a2)--(b3)--(a3);
\node[anchor=north west] at (-.65,-1.05) {$X=\{a_1,b_1\}$};
\end{tikzpicture}
\caption{The seven-edge counterexample in Appendix~\ref{app:packing-augmentation}. The shaded shore isolates the terminal set $X$ by cutting only $vb_2$. The bold path joins $b_1$ to $b_2$. Together with the three direct terminal edges, it attains reward $5/2$, while $h[X]=0$ and $\beta(X)=1$.}\label{fig:seven-edge}
\end{figure}

\section{Complexity of the strongly polynomial construction algorithm}\label{app:fast}

All rewards are doubled. Write $N=2+n+m$ for the original graph size, $S$ for the size of the unit graph obtained from one subproblem in \eqref{eq:common-cone}, and $s$ for the graph size in a recursive call.

\subsection{Solving on the original capacities}\label{app:query}

\begin{lemma}[Sparse value queries]\label{lem:bounded-query}
Let $D$ count the variables, rows and nonzeros of $Ax\le b$. Assume bounded integer entries in $A$, coordinate boxes of width at most $16$, and a known point with all slacks at least one. Maximizing $h^\top x$ to additive error $\epsilon>0$ costs $\OO(D^{5/2})$ operations for graph-polynomial $\|h\|_1,1/\epsilon$, and $\OO(D^{7/2})$ for $\log((1+\|h\|_1)/\epsilon)=\OO(D)$. Bounded-capacity flow queries also return feasible paths within constant additive error.
\end{lemma}

\begin{proof}
Orient cross paths from $A$ to $B$ and same-color paths from bit zero to bit one at a differing endpoint bit. Each of the $k=1+\lceil\log_2 p\rceil+\lceil\log_2 q\rceil$ classes allows every source--sink pair at one reward. Omitting terminal transit, cancellation and path decomposition recover the pairwise optimum. Minimize $\sum_e c_e\ell_e$ over lengths $\ell_e\ge0$ and class potentials $\pi^j$, fixed at zero on sources and at the reward on sinks. Each allowed arc $uv$ imposes $\pi^j_v-\pi^j_u\le\ell_{uv}$, giving $D=\OO(1+s)$. Capping lengths at four and source distances at the reward gives an optimum in $[0,4]$. In the box $[0,8]$, lengths seven and inner potentials three give the required start $x_0$.

Put $\sigma=b-Ax$, $f=-\sum_i\log\sigma_i$ and $J=\nabla^2 f=A^\top\operatorname{diag}(\sigma^{-2})A$. The box rows give $J\succeq I/256$. For $g=\nabla f(x_0)$, the initial slacks and bounded entries give $\|g\|_1=O(D)$. Start short-step path following~\cite[Chapter~3]{NN94} at $x_0$, the center of $f-g^\top x$. Follow $f-\tau g^\top x$ down to $\tau\|g\|_1\le1/1024$, then switch to $f-th^\top x$ at $t=1/[1024(1+\|h\|_1)]$. The gradient change in the $J^{-1}$ norm is at most $16\|\tau g-th\|_1\le1/32$, so one Newton step recenters. With $k_0$ rows, relative steps of order $1/\sqrt{k_0}$ take $O(\sqrt D\log(2+D))$ iterations to initialize and $O(\sqrt D\log((2+D)(1+\|h\|_1)(1+1/\epsilon)))$ in total to reach $t\ge4k_0/\epsilon$.

A $J$-product costs $O(D)$, hence exact conjugate gradients~\cite{HS52} cost $O(D^2)$ per Newton direction. After each step round by bisection to a dyadic mesh of width at most $\min\sigma/[400\max(1,R_0)(k_0+1)]$, with $R_0$ the maximum absolute row sum. Centrality and $\nabla f(x)^\top(x_0-x)=k_0-\sum_i\sigma_i(x_0)/\sigma_i(x)$ bound $1/\min\sigma$ polynomially in $D,(1+\|h\|_1)/\epsilon$. Rounding thus perturbs the local norm by less than a fixed fraction. Recomputing $J$ at the rounded point bounds its common denominator and the Gram determinants of up to $D$ Krylov vectors by numbers of polynomial bit length. For $p=J^{-1}(\nabla f-th)$, the final multipliers $(1-a_i^\top p/\sigma_i)/(t\sigma_i)$ are nonnegative, satisfy stationarity and give gap $O(D/t)$, where $a_i^\top$ is row $i$ of $A$.

For paths, use the box $[-8,8]$ and scale the objective by $K_0=400(H_0+1)$, where $H_0$ bounds three times the arc count plus direct paths. An optimum in $[0,4]$ is at least four from each artificial facet, so a unit-gap certificate has total box multiplier below $1/4$. Dividing by $K_0$ gives arc reward above $W-1/K_0$ and total balance and capacity error $E<1/(4K_0)$. Decompose at imbalanced endpoints, discard fragments ending at inner vertices and trim overloaded edges at bottlenecks. Discarding and trimming each lose at most $4E$, leaving at most $H_0$ paths with gap below $3/K_0$.
\end{proof}

\begin{lemma}[Exact recovery]\label{lem:raw-stock}\label{app:raw}
On the original capacities an exact optimal path flow and matching nonnegative lengths can be recovered in $\OO(N^{9/2})$ operations.
\end{lemma}

\begin{proof}
Recover optimal lengths by enlarging an independent set $F$ of equalities shared by all optima. Its rays $r$ are path vectors $\chi_P$ or slack vectors $u_e$, with rewards $w_r=4,2,0$ for same-group paths, cross paths and slack. At every original optimum $\rho$ the nonnegative integer $r\cdot d_\rho-w_r$ vanishes on $F$. Put $h=\sum_{r\in F}r$. If $c\in\operatorname{span}F$, the threshold sweep of Lemma~\ref{lem:cover-query} gives an $h$-optimal potential, tight on $F$ and hence optimal for $c$. Otherwise project $c$ onto $(\operatorname{span}F)^\perp$ and normalize to $\|u\|_\infty=1$. With $H=(5+6k)m$ bounding the rays per decomposition, query
\begin{equation}\label{eq:raw-query}
 T=8m+1,\quad M=1+m+mHT,\quad B=1+8m(M+1),\quad b=\operatorname{round}(Mu)+Bh .
\end{equation}
Round to nearest by bisection in $[-M,M]$, breaking ties down. Off $\supp h$ projection leaves $c$ unchanged before scaling, so $b\ge0$. Missing an equality in $F$ costs at least $B$. On potentials tight on $F$, $u$ and $c$ have the same minimizers; lengths at most four bound the rounding error in relative cost by $8m$. Decompose the gap-$<1$ flow from Lemma~\ref{lem:bounded-query} and its unused capacity as $b=\sum_r x_r r$. For every original optimum $\rho$, $\sum_r x_r(r\cdot d_\rho-w_r)<T$. Thus every $x_r>T$ gives a tight ray, and $u\cdot b\ge M-m>HmT$ forces one with $u\cdot r>0$. It increases rank. At most $m$ queries cost $\OO(N^{7/2})$.

Extend lengths by truncated class distances. By complementary slackness the tight columns admit $Cz=b_0$, $z\ge0$. Dropping dependent rows gives the system of Dadush, Natura and V\'egh~\cite[Theorem~I.1]{DNV20}. For an affine solution $z$, put $z_i^-=\max\{-z_i,0\}$ and $e=\|z^-\|_\infty$. Their proximity bound~\cite[Corollary~III.2]{DNV20} gives a correction in $\ker C$ of infinity norm at most $\kappa_{\ker C}\|z^-\|_1\le Ke$. Here $\kappa_{\ker C}$ bounds ratios of absolute nonzero coefficients in minimal column dependencies. For $d$ columns with $|C_{ij}|\le M_0$, minors give $K=(d+1)^3(1+dM_0)^d\ge d\kappa_{\ker C}$ (a trivial kernel needs no correction). Set $L=32(d+1)K^3$ and $\delta^{-1}=64(d+1)^2K^3(L+1)$.

For $e>0$ write the correction as $Ke\,y$ and round $\min\{1,z_i/(Ke)\}$ up to the $\delta$-grid to get $\beta_i$. Minimize $t\in[0,4]$ with $\|y\|_\infty\le1$, $\|Cy\|_\infty\le t$ and $-y_i\le\beta_i+t$. Proximity gives optimum zero. The two signs of $C$ preserve size $O(D)$ and bounded entries; at $(y,t)=(0,2)$ all slacks are at least one since $\beta_i\ge-1$. Lemma~\ref{lem:bounded-query} gives $t\le\delta$. A basis solve restores the kernel equations, leaving displacement at most $2Ke$ and error at most $K(K+2)\delta e$.

At each repair set aside one coordinate that will stay positive. For the remaining set $I$ write $E=\|z_I^-\|_\infty$ and maintain $z_j\ge2LE$ off $I$. Stop at $E=0$. If a coordinate in $I$ exceeds $4KE$, repairing $z$ puts it above $2L$ times the new error. Otherwise take a basis extending independent columns outside $I$ and transfer the nonbasic entries in $I$ to it. The resulting point $a$ moves by at most $4K^2E$. The basis rows for the added columns vanish on all columns outside $I$, so $\|a_I\|_\infty\le K\|z'_I\|_\infty$ for every affine solution $z'$. If $e=\|a_I^-\|_\infty>0$, repair $a$: some remaining coordinate then has magnitude at least $e/K$ and is positive by the error bound. In either case the old margins survive a move of at most $LE$, the error at least halves, and one more coordinate can be set aside. At most $d$ repairs cost $\OO(D^{9/2})$, since $\log(1/\delta)=\OO(D)$. The normalized mesh and basis minors add only polynomially many bits per repair. Path decomposition gives $\OO(N)$ original paths.
\end{proof}

\subsection{From large capacities to unit graphs}\label{app:cone}

\begin{lemma}[Parity lattice]\label{lem:cone-decomp}
The decomposition in \eqref{eq:common-cone} can be computed in $\OO(N^4)$ operations. In the lattice of even inner degrees every capacity vector of positive multiplicity has even inner degrees.
\end{lemma}

\begin{proof}
We use the determinant reduction of Bruns and Gubeladze~\cite[proof of Theorem~2.72]{BG09}, keeping a subcone containing $c$ at each step. Eliminate the inner-degree equations over $\mathbb F_2$. Writing $x_I=Ax_J\bmod 2$, a lattice basis consists of $\mathbf e_j+\sum_{i\in I}A_{ij}\mathbf e_i$ and $2\mathbf e_i$ for pivot $i$. In these coordinates complete the independent rays by unit columns to a square integer matrix $V$. The added columns start with coefficient zero. Put $\Delta=|\det V|$. In these lattice coordinates take a nonzero class of order $u$ in $\mathbb Z^m/V\mathbb Z^m$. For this class, some nonzero multiple has fractional coordinates $\alpha_j\le1-1/(4m)$. Over a period there are fewer than $u/4$ coordinates exceeding that threshold, counted over all multiples in total. With $y=V^{-1}c$ choose $i$ minimizing $y_i/\alpha_i$ over $\alpha_i>0$. Replacing column $i$ by $V\alpha$ keeps $c$ in the cone and reduces the determinant to $\Delta\alpha_i$. Thus $O(mF)$ pivots give determinant one, with $F=O((1+m)\log(2+m))$ bounding the initial determinant and cofactor bit lengths. The final coefficients are integers. Each subproblem capacity vector of positive multiplicity is a nonnegative combination of the original rays, by nonnegativity and the zero coefficients of the added columns.

Here is how to find the multiple at the stated cost. For a representative $R/\Delta$, take \mbox{$d=\gcd(\Delta,R_1,\ldots,R_m)$}, $u=\Delta/d$, $a_j=R_j/d$, $h=\lfloor(1-1/(4m))u\rfloor+1$. On a block of $n$ multipliers starting at $s_0$, put $b=a_js_0\bmod u$. The number of multipliers for which fractional coordinate $j$ exceeds the threshold is $S(n,u,a_j,b+u-h)-S(n,u,a_j,b)$, where $S(n,M,a,b)=\sum_{i=0}^{n-1}\lfloor(ai+b)/M\rfloor$. Remove the integer parts of $a/M,b/M$. For $0<a<M$ and $an+b=Mq+r$, counting by height gives $S(n,M,a,b)=S(q,a,M,r)$. Stop when the remaining length is at most $n/E$, $E=32m(1+\log_2u)$, and replace the remaining floors by their arguments. The arithmetic progression sums exactly, and each term changes by less than one, for an error at most $n/E$. With dyadic remainders precomputed, the other steps have quotient $M/a<2E$ when $q\ge2$ and halve the length up to an additive two every two steps. Direct summation handles the final small blocks. Each estimate costs $O((1+\log E)^2)$.

Bisect a block of nonzero multipliers of dyadic length between $u/2$ and $u-1$, retaining the half of smaller estimated mean number of coordinates above the threshold per multiplier. Its initial value is below $1/2$ and rises by at most $4m/E$ per level, so no coordinate of the last multiplier exceeds the threshold. Search costs $\OO(mF)$ per pivot. Maintain a list of generators of the quotient group with relative-order-one entries removed. For incoming numerator $W$ and $g=W_i$, the new numerators of an old representative are $R_i$ in row $i$ and $(gR_j-W_jR_i)/\Delta$ otherwise. Replace the first representative by the discarded column and that representative, retaining the same enlarged lattice and later relative orders. The list has at most $m+\log_2\Delta$ terms, and its update costs $O(mF+m(m+F)(1+\log(\Delta/g)))$. The logarithms telescope to $\log\Delta_0$. Basis updates cost $O(m^2)$ per pivot. Initial dependence elimination on $P=\OO(N)$ paths costs $O(m^2(P+m)^2)$. These costs and extraction of the bounded whole parts fit $\OO(N^4)$. Entries grow at most $m$-fold per pivot, giving graph-polynomial bit lengths for coefficients and residue calculations.
\end{proof}

\begin{lemma}[Degree reduction]\label{lem:unit-size}\label{app:lanes}
Each residual capacity vector reduces to a unit instance of size $S=\OO(N)$ with the same optimal value and a lift preserving its flow denominator.
\end{lemma}

\begin{proof}
Keep chains of fully loaded copies together and record where paths must change edges. Dedicate $\lfloor x\rfloor$ unit copies to each class-direction load $x$ on an edge. Fewer than $2k+2$ copies are shared, since retained capacity is less than load plus two. Pair full arrivals and departures within each class into chains, record their expansions and discard cycles. Conservation bounds unpaired full incidences by opposite fractional incidences, $O(km)$ in total. Full terminal incidences number at most twice the number $h\le m$ of residual paths. Re-pairing preserves class reward, and expanding the disjoint chains in either direction preserves the grid after cycle erasure.

Pack remainders consecutively, splitting each at most once. After canceling opposite flows on each copy, greedily match arrivals to departures by class. Every match exhausts an incidence for that class, giving $O(km+h)$ turns. Replace each incidence by a chain, let the two chains of each used turn meet once, and pair the free ends by even degree. A turn follows its chains to and from their meeting point. Each segment carries at most its unit incidence load. Meeting points have degree four and other new vertices degree two. Contraction lifts any solution and $S=O(1+km+h)=\OO(N)$. The expansions have total length $O(m(m+1))$ and cost $\OO((1+m)^3)$ per subproblem to process.
\end{proof}

\subsection{Value queries and path reconstruction}\label{app:threshold}

\begin{lemma}[A common threshold]\label{lem:cover-query}
On a bounded unit instance a constant number of sparse solves yields optimal potentials covering all internal edges that can have positive length. At a bridge endpoint a constant number of edge-augmentation queries per color suffices to determine the tight terminal labels.
\end{lemma}

\begin{proof}
A single random threshold rounds all vertices to labels without increasing expected cost. For feasible lengths of cost below $W+1$ let $d_A,d_B$ be distances to the nearest red and blue roots. In each color's star, use the branch of the nearest terminal, at radius $r=(2-d_A)_+$ for red and $s'=(2-d_B)_+$ for blue. The terminal distance bounds give $r+s'\le2$ and make both coordinates nonexpansive, also across distinct branches. Use the same uniform $\theta\in(0,1)$ throughout. Choose the larger-radius root for $\theta<|r-s'|/2$, its midpoint with the other root up to $(r+s')/2$, and $O$ thereafter. This fixes terminals. For fixed branches and radius order, taking differences $\Delta$ across an edge gives its expected distance
\begin{equation}\label{eq:threshold-cost}
 \left|\Delta\frac{r+s'}2\right|+
 \left|\Delta\frac{|r-s'|}2\right|=\max\{|\Delta r|,|\Delta s'|\}.
\end{equation}
Across chambers interpolate along both constant-speed tree geodesics. Their convex radii still sum to at most two, and the maximum of their coordinate speeds is constant. Subdividing at chamber changes gives expected edge distance at most its original length. Sweep the intervals between the at most two breakpoints per vertex. Since expected cost is below $W+1$ and costs are integral, one interval attains $W$.

For $k_0$ candidate unit edges put $C=128(k_0+1)^3$ and maximize $8(\sum z_e-Cc\cdot\ell)$ with \mbox{$0\le z_e\le\min(1,k_0\ell_e)$}. Let $F$ consist of the candidate edges of positive length in some optimal potential. For each edge in $F$ choose such a potential. Averaging the chosen potentials' edge lengths allows $z=1$ on $F$. At gap below one, $\eta=c\cdot\ell-W<(k_0+1/8)/C$ and $\sum z_e>|F|-1/8+C\eta$. Nonoptimal thresholds have probability at most $\eta$. An edge missed by every optimal threshold has expected length at most $4\eta$ and unused length at most $\eta$, so $\ell_e\le5\eta$. Thus the $z$ outside $F$ sum to at most $5k_0^2\eta<5/128$ and each edge in $F$ has $z_e>1/2$ and is positive in some optimal threshold potential. The sweep costs at most cubic work.

Check three bridge roots of each color for tightness. If one is not tight, the gap identity at the center and at a tight root shows that the new edge sends at least $1-\epsilon/2-(2+\epsilon)/4>1/3$ to each tight root of its color at gap $\epsilon<2/9$. The new edge has capacity one, so at most two roots can receive this much. Test those roots. If all three initial roots are tight, the same bound excludes a nontight root of their color.
\end{proof}

\begin{lemma}[Cost of repeated value queries]\label{lem:rec-cost}\label{app:persist}
Starting from a unit instance of size $S$, the reductions and path reconstruction take $\OO((1+S)^{7/2})$ operations.
\end{lemma}

\begin{proof}
After a value-preserving split or pure-color cut, the child can exclude previously ruled-out choices at unchanged incidences. A value-preserving choice there would lift to optimal walks using the same turns or colors in the parent. Contract the proposed turns before erasing cycles. At a bridge retain these exclusions only on the larger side. Every half-integral optimum there lifts by the gluing rule of Section~\ref{sec:bridge-case}. Distinct endpoints close locally. A repeated endpoint is paired with two fragments ending elsewhere by augmenting the opposite side at that endpoint. With three tight roots \eqref{eq:bridge-roles} fixes the exterior endpoints. The smaller side starts afresh on each call.

For $k_0$ untested edges $E_0$ minimize cost on $(4k_0+1)c-\mathbf1_{E_0}$. Integrality selects an original optimum maximizing their total length, exposing a positive edge or certifying all lengths zero there. Check all internal edges at termination to select the correct branch. Keep only incident terminals and enough isolated ones to pad each part to three. A local reduction changes $O(1)$ incidences, and removing $d$ inner vertices changes at most $4d$ outside incidences.

Let $U$ count the remaining split pairings and pure-color cuts to be tested. Charge each call against $\Phi(s,U)=Ks^{7/2}+Us^{5/2}$. A failed query costs $\OO(s^{5/2})$ and removes one site. A one-child reduction pays for identifying the value-preserving step and updating incidences from the size decrease. For bridge sizes $a\le b$, $s=a+b+1$,
\begin{equation}\label{eq:bridge-amort}
 s^{7/2}-b^{7/2}-2a^{7/2}
 \ \ge\ s^{5/2}+(2^{7/2}-3)a^{7/2}.
\end{equation}
Indeed $s^{7/2}-(s-1)^{7/2}\ge s^{5/2}$ and $(a+b)^{7/2}-b^{7/2}$ increases with $b$. This pays for the parent and two fresh starts on the smaller side. Removing $d$ further vertices frees at least $db^{5/2}$ on the larger side. At a leaf the subinstances have total size $O(s)$, use $O(s)$ queries and take $O(s^3)$ to join paths. Taking $K$ sufficiently large gives the asserted soft bound.
\end{proof}

\begin{theorem}[Total cost on the original graph]\label{thm:fast-total}
The algorithm of Theorem~\ref{thm:general-algorithm} uses $\OO(N^{9/2})$ arithmetic operations and comparisons, including the original path list and the dual certificate.
\end{theorem}

\begin{proof}
Lemmas~\ref{lem:raw-stock} and~\ref{lem:cone-decomp} cost $\OO(N^{9/2})$ and $\OO(N^4)$. By Lemmas~\ref{lem:unit-size} and~\ref{lem:rec-cost}, each of the $h\le m<N$ unit graphs has size $S_i=\OO(N)$ and costs $\OO((1+S_i)^{7/2})$. Their total is therefore $\OO(N^{9/2})$.
Each output path has at most $m$ edges, so restoring $\algPaths$ paths and checking dual distances fits this bound. For Section~\ref{sec:small-parts}, Orlin's circulation algorithm takes $O(m\log n\,(m+n\log n))$ operations~\cite{Orl93}. All other small parts use integral pairings, doubling when required.
\end{proof}

\section{Local structure of adjacent vertices in the bridgeless case}\label{app:star}

Assume the bridgeless case of Section~\ref{sec:finish}: the center alone attains $W=4Q$, every split is strict, and one saturated flow has slack on all internal edges. To exclude a vertex with just one terminal edge we compare minimizing potentials for splits at adjacent vertices. A witness for a split is such a minimizing potential.

\subsection{Splits and capacity reductions at one vertex}\label{app:split-loss-proof}
Number the four incidences $1,2,3,4$. Cut paths at the vertex and let $x_r$ be the mass of fragments ending at terminal $r$. Write $x(C)=\sum_{r\in C}x_r$ and $h(x)=\max(0,\max_{C\in\{A,B\},\,r\in C}(2x_r-x(C)))$. Under $w=\metric/2$ the maximum reward is $(\sum_r x_r-h(x))/2$: pair distinct roots within each color, then pair the surpluses across colors. For the matching upper bounds assign every endpoint weight $1/2$, or assign one root zero, its color mates one and all opposite roots $1/2$. Thus on a saturated same-color flow with fragment vectors $x_i$, pairing $ij\mid kl$ loses
\begin{equation}\label{eq:local-loss}
 \tfrac12\bigl(h(x_i+x_j)+h(x_k+x_l)\bigr).
\end{equation}
Join fragments on one incidence at its far end, and fragments on paired incidences across the new edge. This respects capacity, so local loss bounds global loss.

\begin{lemma}[Loss at a vertex with one terminal edge]\label{lem:one-terminal-loss}
If $vr$ is the only terminal edge at $v$, each of the three splits loses $1/2$ at reward $\metric/2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:split-loss} and parity, the only alternative in doubled-metric units is $\lambda=(4,2,2)$ up to order. Delete the star consisting of $v$ and its four incident edges, pin its three nonterminal neighbors to $U=(U_1,U_2,U_3)$, and denote minimum exterior cost minus $W$ by $F(U)$. Restoring the star costs $m(U)=\min_z(\dist(z,r)+\sum_i\dist(z,U_i))$. Pairing the terminal edge with $i$ and the other two edges $j,k$ together costs $c_i(U)=\dist(r,U_i)+\dist(U_j,U_k)$. The original even gap and the three split optima give the common lower bound
\begin{equation}\label{eq:single-arm-floor}
 F(U)\ge L(U)=\max\bigl\{2\mathbf1_{U\ne(O,O,O)}-m(U),\,\max_i(-\lambda_i-c_i(U))\bigr\}.
\end{equation}
At a witness $U^{(i)}$ to split $i$, equality holds with $-\lambda_i-c_i(U^{(i)})$. Thus the three witnesses give exact values of one function. Its parity is that of the number of prescribed midpoint labels, and minimizing \eqref{eq:exterior-submod} over exterior labelings gives that inequality for $F$.

Round $L(P)$ up to the required parity and start unknown upper bounds $\overline{F}(P)$ at $+\infty$. For tuples $P,Q$ with finite upper bounds, group the outputs of $\meet,\joinL,\joinR$ (weights $2,1,1$) as $Z_j$ with total weight $\omega_j$. By \eqref{eq:exterior-submod}, $G=2(\overline{F}(P)+\overline{F}(Q))-\sum_j\omega_j L(Z_j)$ bounds $\sum_j\omega_j(F(Z_j)-L(Z_j))$ from above. Each difference is nonnegative and even. Hence $G<0$ rules out the labels; otherwise
\begin{equation}\label{eq:closure-update}
 \overline{F}(Z_j)\ \leftarrow\ \min\!\left\{\overline{F}(Z_j),\ L(Z_j)+2\left\lfloor G/(2\omega_j)\right\rfloor\right\}.
\end{equation}
Iterate until contradiction or stability. Renaming within a color commutes with all three operations. Folding extra roots onto retained roots of their color fixes the pins and maps edges to edges. Since the retained labels embed isometrically, folding preserves the minimum exterior cost.

Take $r$ red. The nine entries of the three witness triples, together with $r$, fit in $\Gamma_{10,9}$. Up to renaming, $L(U)=-4-c_1(U)$ leaves $(r,t,t),(r,t,M),(r,M,t),(r,M,M),(R,t,t)$, where $t\ne r$ is red, $b$ is blue, $M=M_{tb}$ and $R=M_{rb}$. Test the first witness against each candidate for the other two by \eqref{eq:exterior-submod} with lower bound $L$. Only $(r,M,M)$ admits both, with $72$ choices for each. Pairing them modulo simultaneous renaming fixing $r$ leaves $27$ triples. Start with the three exact witness values and apply \eqref{eq:closure-update} to every pair with finite bounds. The first round gives $G<0$ for nine triples, the second for the remaining eighteen.
\end{proof}

\begin{lemma}[Spare capacity on three internal edges]\label{lem:spare}\label{sec:prices}
At a vertex with one terminal edge, a saturating multiflow exists after the capacities of the three internal edges are simultaneously reduced from $1$ to $2/3$.
\end{lemma}

\begin{proof}
Suppose that reducing the three internal capacities equally first brings a noncentral potential down to cost $W$ at $\tau<1/3$. Let $r$ be the adjacent terminal, $U_1,U_2,U_3$ the other neighbor labels, $z$ the label of the inner vertex, and $D(z)=\sum_i\dist(z,U_i)$. The original excess over $W$ is a positive even integer $\tau D(z)<4$, so $\tau D(z)=2$ and $D(z)>6$. The other neighbors are not all labeled $O$. Thus changing the center leaves the potential noncentral, with original cost at least $W+2$. Hence $z$ minimizes $S(z)=\dist(z,r)+D(z)$ and maximizes $D$ among minimizers, since a larger $D$ would reach $W$ earlier.

Now $S(z)\le S(O)\le8$, so $\dist(z,r)\le1$. If $z$ is a midpoint between $r$ and an opposite-color terminal $t$, then $D(z)=7$ and $S(z)=S(O)=8$. All four neighbor labels are therefore terminals. For each such label $u$, \eqref{eq:gamma-distances} gives $2\dist(z,u)=\dist(r,u)+\dist(t,u)$. Summing gives $2S(z)=S(r)+S(t)$, so minimality gives $S(r)=S(z)$, yet $D(r)=8>D(z)$. Thus $z=r$ and some internal edge has length at least three. Every tight path on this edge has length at most four, leaving at most one unit of length beyond $z=r$. All other terminals are at distance at least two from $r$, so the full load $1-\tau>1/2$ ends at $r$. Pairing it with the terminal edge to $r$ retains this load and loses less than $1/2$, contradicting strict loss. The full reduction by $1/3$ is therefore feasible.
\end{proof}

\subsection{Internal lengths under a potential of slack two}

\begin{lemma}[Exclusion of length four]\label{lem:no-four}
If a potential has cost $4Q+2$, it assigns length strictly less than four to every internal edge.
\end{lemma}

\ProofIdea
A length-four edge carries just one same-color pair. At either end the failed splits force distinct blue destinations. The same paths then force equal blue destinations at the other end.

\begin{proof}
Suppose first that $\rho$ gives length four to two edges $e,f$. Reduce $f$ by $1/2$. Every noncentral potential starts at least two above $W$ and loses at most two. Hence $\rho$ is tight. The saturated edge $e=vw$ carries a single red pair $s,t$. At each end, matching the fragments by \eqref{eq:local-loss} would give a lossless split if the endpoint had a red terminal neighbor. It therefore has exactly one terminal edge, to a blue root. Each of the two remaining internal edges has length zero and carries $1/2$ of each color.

At $v$ replace the star by four half-capacity shortcuts from $w$ and the blue root $b$ to the other neighbors $u_1,u_2$. For a witness $\pi$ against the unit split $wu_1,bu_2$, let $S$ be its excess on the shortcut graph, with $f$ still reduced by $\delta=1/2$. Write $d=d_\Gamma$ and $(z,x,y)=(\pi(w),\pi(u_1),\pi(u_2))$. The difference of pairing costs is $\Delta=d(z,y)+d(b,x)-d(z,x)-d(b,y)$. Choose one blue path independently from each of the two half-unit bundles through $u_1,u_2$, with probability $2f_P$ for a path of flow $f_P$ in its bundle. Write $c,c'$ for their respective destinations and $\mathbb E$ for expectation under this choice. Let $R$ be the sum of the lengths of $(s,x,z,t)$, $(s,y,z,t)$, $(b,x,c)$ and $(b,y,c')$, less sixteen. Then
\begin{equation}\label{eq:four-blocker}
 4+2S+2\delta d_\pi(f)\ \le\ \Delta\ \le\ 4+\mathbb E R\ \le\ 4+2S .
\end{equation}
The first bound compares the failed split (loss at least two) with the half shortcuts. For the second, regroup $R-\Delta+16$ along $(s,x,z,t)$, $(b,y,c')$, $(s,y,b)$ and $(t,z,x,c)$, with endpoint distances totaling twelve. Exchanging branches treats the other split. The last bound counts the excess of the actual paths. Thus $d_\pi(f)=0$ and the exterior tails attain their distance bounds.

Meet each of the two split witnesses with $\rho$. On every tail both label sequences advance to its root. The first starts there or at an opposite root, so their meet still advances at each step by the distances in \eqref{eq:gamma-distances}. On the shortcuts the equality labels give zero local excess. Both maps are therefore tight on the same flow. Their meet restores the star at shortcut cost, and restoring $f$ adds less than two. The result must be central. At $w$ this requires distinct midpoints $M_{tc},M_{tc'}$. Thus $c\ne c'$ and every blue path through $w$ joins $c$ to $c'$, forcing equal destinations on its other two internal edges. Interchanging $v,w$ forces them to differ.

Now reduce a single length-four edge $e$ by $1/2$. Potentials of cost $W$ after this reduction that give $e$ length four agree on its oriented pair $s,t$ from the actual paths. If an endpoint is adjacent to the terminal that labels it, choose a positive edge $g$ on an alternate internal path under one such potential. Let $k$ be the maximum such length of $g$. Reductions $1/2-k\varepsilon/4$ on $e$ and $\varepsilon$ on $g$ preserve saturation for small $\varepsilon>0$ by finiteness. The pure load on $e$ then exceeds $1/2$, giving a lossless split. An edge to another red root also gives a lossless split by fragment matching. Thus each end has one blue terminal edge and two internal edges of length zero besides $e$.

Keep $e$ at $1/2$. At each end choose capacities in $[1/2,1]$ summing to $3/2$ on the other internal edges, and interpolate to these choices. The two extreme choices at each end are $(1,1/2)$ and $(1/2,1)$. Before the end both must carry positive $e$-flow, or pairing $e$ with its sole continuation loses less than $1/2$. When a decreasing potential cost first reaches $W$ at parameter $\lambda<1$, let $a$ be the length this potential assigns to $e$ and $\xi,\zeta$ the two terminal prefix lengths. Tightness gives $\xi+a+\zeta=4$. Restoring capacities would give excess at most $a/2+\lambda(\xi+\zeta)/2=2-(1-\lambda)(4-a)/2$.
This is below two unless $a=4$, when the two prefixes have length zero and cannot block the reduction. Thus all corners are feasible. At each, both blue shares are $1/2$, since a smaller share gives a lossless split.

At a corner let $H_i$ have two blue shortcuts of capacity $1/2$ and one red shortcut $wu_i$ of capacity $\gamma$. Here $\gamma=1/2$ and the same calculation will also apply with $\gamma=1/3$. For a witness to the split $wu_i,bu_j$, write $a_h=d_\pi(wu_h)$, $b_h=d_\pi(bu_h)$, and $S$ for excess with all four capacities equal to $1/2$. Comparing first with feasible $H_i$ and then with the failed split gives
\begin{equation}\label{eq:corner-four}
 (1-2\gamma)a_i+a_j\ \le\ 2S\ \le\ a_j-a_i+b_i-b_j-4 .
\end{equation}
Since $b_i-b_j\le4$ and $\gamma<1$, this forces $a_i=b_j=0$, $b_i=4$ and $2S=a_j$. Thus $\pi(w),\pi(u_i),\pi(u_j)$ are $(c_i,c_i,b)$ with $c_i$ a blue root distinct from $b$. Meet with $\rho$ on $H_i$. The two resulting potentials have equal red shortcut lengths and are tight on the common midpoint of the two corner graphs. Meeting them and restoring the star costs less than two, forcing $c_1\ne c_2$ by unique centrality. As above, the same blue paths force equality at the other end, contradicting its symmetric calculation.
\end{proof}

\begin{lemma}[An edge of length three]\label{lem:three}
A potential $\rho$ of cost $4Q+2$ has at most one internal edge $e$ with $d_\rho(e)=3$. If there is such an edge, its endpoint labeled by a terminal $s$ has a terminal edge to $s$, and every other internal edge has length at most one under $\rho$. All such potentials assigning length three to the same oriented edge agree on the labels of its two endpoints.
\end{lemma}

\ProofIdea
Two edges of length three force incompatible labels at their ends by the shortcut comparison of Lemma~\ref{lem:no-four}. For a single such edge the same comparison gives a shortcut of fractional cost. Integrality then forces the endpoint labeled $s$ to be adjacent to $s$.

\begin{proof}
Lemma~\ref{lem:no-four} permits a $2/3$ reduction on any internal edge. If $\rho$ gives length three to $e=vw$ and $f$, reduce $f$ by $2/3$. Then $e$ is saturated, with labels $s,M_{t\beta}$ for distinct red roots $s,t$. Matching fragments again excludes a red terminal neighbor or two blue ones at either end. Each end has one blue terminal edge, and its remaining edges carry half a unit of each color. The other inner neighbors have label $s$ at $v$ and $M_{t\beta}$ or $t$ at $w$. Equality in \eqref{eq:four-blocker} with $\delta=2/3$ gives $d_\pi(f)=0$ and tight tails. For the listed endpoint labels the same stepwise meets preserve tightness. Their meet restores the star at no cost increase and gives $f$ length at most two. Restoration costs at most $4/3$, forcing the center. At $v$ this forces equal blue destinations at the other end, while with equal destinations the meet at $w$ is noncentral. This excludes a second length-three edge.

Reduce $e$ alone by $2/3$. Every tight witness assigning length three sees the same pair $s,t$. Different orientations or midpoint indices would give a tight meet of length two on $e$, hence excess $4/3$ on restoration, impossible by parity. If another edge $g$ has length two, reduce both by $2/5$. The reduction preserves saturation since slack-two potentials have at most one length three and all other potentials of positive slack have at least four. The pure load $3/5$ excludes red terminal neighbors at either end. Each end has one blue terminal edge, and the other internal edges have length zero at $v$ and at most one at $w$, so $g$ is not incident to $e$.

It remains to show that $v$ is adjacent to $s$. Otherwise fragment matching leaves, besides $e$, an edge $vb$ to a blue root and two edges $vu_1,vu_2$ of length zero. With $e$ at $1/3$ we claim that these can have any capacities in $[1/2,5/6]$ summing to $4/3$. The two extreme choices are $(1/2,5/6)$ and $(5/6,1/2)$. First reduce each by $1/6$. The only additional equality that can obstruct this first step has lengths $(2,2,2)$ on the three edges. Its meet with $\rho$ restores to a noncentral potential of excess below two. Continue to the indicated corner. Both other edges carry positive $e$-flow, since otherwise there is a lossless split. If a potential $\chi$ first blocks at total reduction $U<2/3$, its meet $\lambda=\rho\meet\chi$ is also tight. For $\tau=\chi,\lambda$ write $a_\tau=d_\tau(e)$ and $\xi_\tau=d_\Gamma(s,\tau(v))$. The two incident lengths are bounded by $\xi_\tau$ on the tight prefixes. If $\lambda$ does not give both ends of $e$ label $O$, take $\tau=\lambda$. Length $a_\lambda=3$ would force zero lengths under $\chi$ on $vu_1$ and $vu_2$. Otherwise $a_\lambda\le2$ and $\xi_\lambda+a_\lambda\le3$. If both meet labels are $O$, take $\tau=\chi$ instead. Along the tight path $\xi_\chi\ge2$ and $\xi_\chi+a_\chi\le3$. These inequalities follow from the positions on the $s$--$t$ geodesic. Restoring capacities costs at most $(2/3)a_\tau+U\xi_\tau<2$, contradicting noncentral even excess. The corners therefore exist, with both blue shares equal to $1/2$.

In \eqref{eq:corner-four} take $\gamma=1/3$. The witness is tight on $H_i$ with labels $(c_i,c_i,b)$, as is its meet with $\rho$. The blue shortcuts now cost two together, and the red shortcut costs $1/3$ or $2/3$. Every other cost and $W$ is integral, a contradiction. Hence $vs$ is an edge. The $2/5$ reduction rules it out if any internal edge has length two.
\end{proof}

\subsection{Split witnesses at adjacent vertices}\label{sec:interface}
Use \eqref{eq:single-arm-floor} with $\lambda=(2,2,2)$. Whenever Lemmas~\ref{lem:spare}--\ref{lem:three} exclude slack two for a noncentral extension $(z,U)$, parity gives the stronger bound $F(U)\ge4-\dist(z,r)-\sum_i\dist(z,U_i)$.

\begin{lemma}[Repeated labels in the three optimal split potentials]\label{lem:profiles}
For each split $i$, one can choose a minimizing triple $U^{(i)}$ for the exterior cost plus the split cost so that the three triples have the form
\begin{equation}\label{eq:barrier-form}
 U^{(i)}_i=r,\qquad U^{(i)}_j=U^{(i)}_k=x_i,\qquad
 F(U^{(i)})=-2.
\end{equation}
For $r\in A$, record for each split $i$ the group of its repeated label $x_i$. The possible ordered triples of labels are
\begin{equation}\label{eq:56-profiles}
 \mathrm{AAA}:(c,c,c),\quad
 \mathrm{AAB}:(c,c,b),\quad
 \mathrm{ABB}:(c,b,d),
\end{equation}
up to reordering the three internal edges, where $c\in A\setminus\{r\}$ and $b,d\in B$, with $b\ne d$. For $|A|=p$ and $|B|=q$ there are $(p-1)(1+3q^2)$ ordered triples $(x_1,x_2,x_3)$ (Figure~\ref{fig:profiles}).
\end{lemma}

\begin{proof}
Updating the bounds as in \eqref{eq:closure-update} leaves 21 patterns of form \eqref{eq:barrier-form} up to renaming. They are AAA, AAB, ABB (distinct blues), AAM and MMM, with M a midpoint. In AAM its red coordinate differs from $r$ and the terminal entries. In MMM the red coordinate is common and the blue coordinates distinct.

On one saturated flow write $a_i$ for the amount from the terminal edge to edge $i$ and $t_{ij}$ for the turn $ij$. For witness $i$ sum, with flow weights, four minus the endpoint distances of the two exterior fragments of each path through the star. This deficit $D_i$ is at least two by \eqref{eq:duality-gap}, since the exterior costs $W-2$ and paths avoiding the star have length at least four. The bound is strict if a positive-length exterior edge has slack. The endpoint distances give
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Repeated labels & Deficit sum & Upper bound\\
\midrule
$\mathrm{AAA}:(c,c,c'),\ c'\ne c$ & $D_1+D_2+D_3$ & $4(a_1+a_2)+8a_3$\\
$\mathrm{AAA}$, distinct & $D_1+D_2+D_3$ & $4\sum a_i$\\
$\mathrm{AAM}$ & $D_1+D_2+2D_3$ & $6\sum a_i+2(a_3+t_{13}+t_{23})$\\
$\mathrm{MMM}$ & $D_1+D_2+D_3$ & $6\sum a_i$\\
$\mathrm{AAB}$, distinct reds & $D_1+D_2$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
Since $\sum a_i=1$, reducing edge three by $2/3$ (Lemma~\ref{lem:no-four}) gives $a_3\le1/3$, so the first bound is $4+4a_3\le16/3<6$. The second is $4<6$. In the third, Lemma~\ref{lem:spare} gives $a_3+t_{13}+t_{23}\le2/3$, hence $6+2(2/3)=22/3<8$. For the last two rows choose a flow slack on all internal edges. Some witness assigns two neighbors the distinct labels $r,x_i$. Their connecting path after deletion of the star (Section~\ref{sec:finish}) contains a positive-length edge with slack. Strictness excludes equality in both rows, leaving \eqref{eq:56-profiles}.
\end{proof}

\begin{figure}[tb]
\centering\begin{tikzpicture}[scale=.86,every node/.style={font=\small},root/.style={circle,draw,inner sep=2pt},a/.style={text=red!70!black},b/.style={text=blue!70!black}]
\foreach \x/\kind/\lone/\ltwo/\lthree in {0/AAA/c/c/c,4.8/AAB/c/c/b,9.6/ABB/c/b/d}{
 \begin{scope}[xshift=\x cm]
 \node[root] (v) at (0,0) {};
 \node[a] (r) at (0,1.35) {$r$};
 \draw[thick] (v)--(r);
 \foreach \ang/\i/\lab in {210/1/\lone,270/2/\ltwo,330/3/\lthree}{
  \node[root] (u\i) at (\ang:1.15) {};
  \draw (v)--(u\i);
  \def\own{c}\edef\actual{\lab}\ifx\actual\own\def\col{a}\else\def\col{b}\fi
  \node[below=2pt,\col] at (u\i) {$x_{\i}=\lab$};
 }
 \node at (0,-2) {$\mathrm{\kind}$};
 \end{scope}
}
\end{tikzpicture}
\caption{The three possible triples when $r$ is the only terminal neighbor. The repeated label for split $i$ is $x_i$. Red and blue denote $A$ and $B$.}\label{fig:profiles}
\end{figure}

\begin{lemma}[Comparison across an internal edge]\label{lem:adjacent-stars}
Suppose an inner vertex $v$ has a single terminal edge to $s$. For no internal edge $vw$ can the witness in \eqref{eq:barrier-form} pairing $vw$ with the terminal edge have its repeated label of the same color as $s$.
\end{lemma}

\begin{proof}
Delete $v,w$. At each outer incidence attach a unit edge to a separate leaf, allowing shared outer neighbors. Write $H(P)$ for minimum exterior cost minus $W$ with leaf labels $P$, the two at $v$ first. Even inner degrees give midpoint-count parity, and minimizing \eqref{eq:exterior-submod} gives that inequality for~$H$.

For fixed outer labels $P$, let $C_L(P)$ be the minimum local cost for the chosen modification $L$ at an endpoint with one terminal edge. The original star and the star with one internal capacity reduced to $1/3$ both have loss $\delta_L=0$ by Lemma~\ref{lem:no-four}. A vertex split has $\delta_L=2$ by \eqref{eq:barrier-form}. Gluing across the leaves gives
\begin{equation}\label{eq:pair-lower}
 H(P)\ge-\delta_L-C_L(P).
\end{equation}
A witness at $v$ labeling $w$ and the two neighbors $(a,p,q)$ pays the outer edges at $w$ by pinning its leaves to $a$. Let $T_w$ be the terminal neighbors of $w$ in the original graph. Deleting the edges $wt$ for $t\in T_w$ gives $H(p,q,a,\ldots,a)\le-2-\sum_{t\in T_w}d_\Gamma(a,t)$.
If $|T_w|=1$, exchange the two ends for the reverse bound. If $|T_w|=2$, pair the two terminal edges. With inner neighbor labels $i,j$, restoring $w$ at $O$ adds at most $d(O,i)+d(O,j)-d(i,j)\le4$ for $d=d_\Gamma$. The split loss and noncentral restored excess are each at least two ($i=j=O$ recovers no loss). Equality forces $i=j=b$ a root. Restoration at $b$ gives these two edges total cost at least eight, so $b$ is a third root of their color. Pairing the two terminal edges costs four, giving $H(b,b,b)\le-6-d(s,b)$.

Take $s$ and the repeated label toward $w$ red. Enumerate \eqref{eq:56-profiles} at a one-terminal end and the distinct root triples at a two-terminal end, modulo exchange of the two outer incidences or the two terminal edges, respectively. Up to simultaneous color-preserving renaming the counts are
\begin{equation}\label{eq:pair-count}
\renewcommand{\arraystretch}{1.28}
\setlength{\arraycolsep}{7pt}
\begin{array}{c|rrr}
 & \mathrm{AAA} & \mathrm{AAB} & \mathrm{ABB}\\ \hline
 |T_w|=1 & 53 & 124 & 156\\
 |T_w|=2 & 9 & 11 & 13
\end{array}
\end{equation}
Restrict free labels in $C_L$ to $O$, the named roots and their midpoints. This only weakens \eqref{eq:pair-lower}. Round the strongest lower bound up to parity and apply \eqref{eq:closure-update} to the witness bounds. Each of the $366$ patterns yields a contradiction. At most five roots of either color occur.
\end{proof}

\vspace{-18pt}
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\vspace{-6pt}
\begingroup
\fontsize{10}{11.5}\selectfont
We designed and coordinated a collaborative workflow in which Google's Gemini and OpenAI's GPT worked in parallel in a shared GitHub repository and checked each other's mathematical arguments. Through this collaboration, the two models jointly discovered the proof of the main theorem. GPT also assisted with the Lean~4 formalization and the preparation of the manuscript.

We have carefully reviewed the entire manuscript and understand the overall proof strategy and the intuition behind the main arguments. We take full responsibility for the contents of this paper.
\par\endgroup

\end{document}